\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{How many moments determine the entropy of Gaussian chaos?}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amssymb,booktabs,longtable,array,calc,adjustbox}
\usepackage{etoolbox,seqsplit,listings}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}
\newcommand{\inlineclaim}[3]{%
  \par\addvspace{12bp}
  \refstepcounter{statementnumber}\label{thm:#2}%
  \noindent{\sffamily\bfseries #1~\thestatementnumber.} \emph{#3.}%
}
\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}
\newcommand{\inlineclaim}[3]{%
  \begin{statementblock}{#1}{#2}{#3}
  \end{statementblock}%
}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Two Gaussian polynomial vectors can agree in law on every proper subset of their coordinates and still have different relative entropies. We determine the least joint moment order that recovers entropy to error \(o(\kappa^k)\) uniformly in dimension. Here the coordinates have identity covariance and individual chaos orders in \([s,m]\), \(\kappa\) is the fourth moment excess of the length, and \(m,k\ge2\). With \(h=\max(2,\lceil m/s\rceil)\) the answer is \(kh\) except for an explicit correction when \(h\ge3\) and \(m=(h-1)s+1\). For orders one through three and \(k=3\), moments through order eight suffice and those through order seven fail. At the cutoff a polynomial estimator achieves error \(O_{m,k}(\kappa^{k+1/2})\). Below it even arbitrary estimators fail in fixed dimension.

\end{abstract}

\section{Can dependence escape a fourth moment test?}

Consider six measurements. Suppose the complete joint law of every five is known. How much can still be hidden in the sixth?

Take four complex Gaussian inputs on the pendant edges of a tree and a fifth on the edge joining its two central vertices. At each leaf report the real part of its input. At each center report a noisy real part of the product of its three incident inputs, conjugating at one end of every edge. Insert a quarter-turn at one center. What if the missing measurement is a leaf on the opposite side? The arrows trace the path from the marked center to the missing leaf.

\[\adjustbox{max width=\linewidth}{$\displaystyle \begin{tikzpicture}
\draw[gray,thick] (0,0.85) -- (1.5,0) -- (0,-0.85) (4.1,0) -- (5.6,-0.85);
\draw[accent,very thick,->] (1.5,0) -- (3.91,0);
\draw[accent,very thick,->] (4.1,0) -- (5.44,0.76);
\foreach \x/\y in {0/0.85,0/-0.85,4.1/0,5.6/-0.85}
  \fill (\x,\y) circle (2.5pt);
\fill[accent] (1.5,0) circle (3.6pt);
\draw[thick] (5.6,0.85) circle (3.6pt);
\node[below] at (2.80,-0.15) {quarter-turn};
\node[right] at (5.8,0.85) {omitted};
\end{tikzpicture}$}\]

A rotation on one edge adds a phase at one endpoint and subtracts it at the other, since exactly one factor is conjugated. It preserves the input law. Two rotations therefore move the entire quarter-turn to the open circle. The same argument works along the path to any omitted vertex. With all six vertices present there is nowhere to put the turn. The product moment detects it. After normalization this changes the leading entropy at scale \(\kappa^2\). The proof below makes the noise itself a third-order chaos and quantifies the difference.

\section{Why eight moments can suffice}\label{sec:1}

\inlineclaim{Remark}{obstruction}{Three cubic centers} The same question at scale \(\kappa^3\) has a surprise. If orders one through three are allowed, eight moments suffice and seven fail. A simple count would have asked for nine. A cubic vertex supporting two leaves has only one slot left, so three such vertices cannot join into a connected diagram.

The example concerns a joint moment of order six. Even an unlimited supply of moments on five coordinates would miss it. The issue is which coordinates can appear together.

Two facts explain why the example is extremal. A matching in a connected Gaussian pairing counts how many small contractions must occur. The entropy expansion then cancels every graph that falls apart upon deleting one vertex. Taken together these facts bound the orders that can contribute at any prescribed power of \(\kappa\).

There is an analytic obstacle before either count can be used. A small error in variation can still carry large entropy. We bound the entropy lost during an arbitrarily short Gaussian smoothing and then compare the smoothed laws. The \hyperlink{sec-proof-3}{determinant estimate} that makes this possible has a second application. At the end we use it to quantify what happens when the same polynomials are measured in many correlated directions.

\hypertarget{sec-proof-2}{}

\hypertarget{sec-when-one-moment-controls-the-full-distribution}{}

\section{When one moment controls the full distribution}\label{when-one-moment-controls-the-full-distribution}

Take a vector of centered polynomials of independent standard Gaussians. Suppose each coordinate belongs to one Hermite degree, possibly different from its neighbors. How close is the joint distribution to Gaussian if the fourth moment of its length is nearly Gaussian? Relative entropy tests even very small regions of high density. A comparison that discards a small exceptional event does not answer this question.

Let \(F=(F_1,\ldots,F_d)\) have coordinates in Gaussian chaoses of orders \(1\le m_i\le m\). That is, \(F_i\) is a square-integrable linear combination of products of Hermite polynomials of total Hermite degree \(m_i\). Suppose \(\mathbb E|F|^2=d\) and put

\[\adjustbox{max width=\linewidth}{$\displaystyle                 \kappa=\mathbb E|F|^4-d(d+2).$}\]

\begin{statementframe}

\textbf{Theorem.} For any fixed \(0<\theta<1\), if \(\kappa\le\theta\), then

\[\adjustbox{max width=\linewidth}{$\displaystyle         D_{\rm KL}(\mathcal L(F)\Vert\gamma_d)\le C_{m,\theta}\kappa .$}\]

\end{statementframe}

Here \(\gamma_d\) is standard Gaussian and \(D_{\rm KL}(\mu\Vert\gamma)\) is the integral of \(\log(d\mu/d\gamma)\) under \(\mu\), infinite in the absence of absolute continuity. The constant is independent of \(d\). Even the identity covariance assumption is unnecessary under the stated trace normalization.

For comparison, Nourdin, Peccati and Swan, Theorem 4.1 \cite{arx13041255} bound entropy relative to the covariance-matched normal by \(O(\Delta|\log\Delta|)\) for sequences with fixed dimension, fixed coordinate orders and a positive definite limiting covariance. For identity covariance \(\Delta=\kappa\). Herry, Malicet and Poly, Theorem 13 and Corollary 14 \cite{hmp} already obtain a linear rate via Fisher information for fixed-dimensional isotropic sequences converging to a Gaussian, and a uniform scalar entropy bound. Here the number of outputs can grow arbitrarily. The hypothesis above only normalizes the trace, and the constant depends on the maximal order and the threshold. Maitre \cite{arx261222618} gives a dimension-free entropic result for normalized sums of independent copies with a Poincare inequality. Our inputs need no such sum structure.

The linear rate in the fourth moment is best possible already for a single quadratic. Put \(F=(\chi_N^2-N)/\sqrt{2N}\), so \(\kappa=12/N\). Expanding its characteristic function at a fixed frequency one gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \log\mathbb E e^{iF}
 =-i\sqrt{N/2}-(N/2)\log(1-i\sqrt{2/N})
 =-\tfrac12-i\sqrt{2}/(3\sqrt N)+O(N^{-1}).$}\]

Testing with the sine function gives total variation at least \(c/\sqrt N\) for large \(N\). Pinsker\textquotesingle s inequality gives an entropy lower bound \(c'/N\).

\hypertarget{sec-how-many-moments-are-needed}{}

\subsection{How many moments are needed?}\label{how-many-moments-are-needed}

Now require identity covariance. The linear bound leaves open how much smaller the entropy can be when skewness vanishes. Write \(C_j\) for the joint cumulant tensor of order \(j\) and \(|C_j|\) for its Euclidean norm over all ordered indices. For \(m\ge2\) let \(s\) be the least allowed order and \(h=\max(2,\lceil m/s\rceil)\). We will prove, as \(\kappa\to0\) uniformly in dimension,

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_{\rm KL}(\mathcal L(F)\Vert\gamma_d)
 =\tfrac12 W_{2h}+O_m(W_{2h}^{3/2}+\kappa^{5/2}),
 \qquad W_b=\sum_{j=3}^b |C_j|^2/j!.$}\]

In particular when \(W_{2h}=O(\kappa^2)\) this resolves the quadratic scale. There are examples with entropy comparable to \(\kappa^2\) but \(W_{2h-1}=o(\kappa^2)\). When \(h\ge3\), a shared product of hidden Gaussian inputs first appears at this scale when two groups of observations are multiplied together. Thus the cutoff is four when \(m\le 2s\), and rises by two each time \(m/s\) passes another integer. To compute the entropy even when the leading term is larger, we give a polynomial in cumulants through degree \(kh\) with additive error \(O_{m,k}(\kappa^{k+1/2})\) for any fixed integer \(k\ge2\). The coefficients use the derivative of a graph coloring polynomial, as in the lattice entropy expansion discussed below. We also obtain exponentially small additive error from a growing list of moments.

Bobkov, Chistyakov and Götze, Theorem 6.1 \cite{arx11043994} give entropic Edgeworth expansions for normalized sums of independent identically distributed variables and vectors. Related density expansions include Mansanarez, Poly and Swan \cite{arx251014002} and Mansanarez \cite{arx261119528} in the scalar case. Chen, Chen and Liu \cite{arx260907066} study Sobolev density approximation in fixed dimension. The difficulty here is controlling the logarithm of the density when the output dimension is unrestricted. Our proof first controls the information lost by a short Gaussian smoothing, then estimates Hermite coefficients in a range growing as the fourth moment excess decreases.

\hypertarget{sec-reduction-to-a-polynomial-matrix}{}

\subsection{Reduction to a polynomial matrix}\label{reduction-to-a-polynomial-matrix}

For finite inputs write \(L=\Delta-x\cdot\nabla\), so \(LF_i=-m_i F_i\). Choose the row \(U_i=DF_i/m_i\). Its Gaussian divergence is \(F_i\). The matrix \(S=U(DF)^\top\) has entries

\[\adjustbox{max width=\linewidth}{$\displaystyle  S_{ij}=\frac{(L+m_i+m_j)(F_iF_j)}{2m_i},\qquad
 \mathbb E S=\Sigma=\mathbb E FF^\top .$}\]

The product has degrees \(m_i+m_j-2r\) for \(0\le r\le\min(m_i,m_j)\). Thus the multiplier is \(r/m_i\), between zero and one, vanishing on the highest degree. The top component has squared norm at least \(\Sigma_{ii}\Sigma_{jj}+\Sigma_{ij}^2\) by the permutation argument in the growing Hermite expansion below. Removing also the constant gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \operatorname{Var} S_{ij}
 \le \mathbb E F_i^2 F_j^2-\Sigma_{ii}\Sigma_{jj}-2\Sigma_{ij}^2 .$}\]

Summing and using the trace normalization yields

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathbb E|S-I|^2\le\kappa-|\Sigma-I|^2,\qquad
 \|U\|_{\rm op}^2=\|S\operatorname{diag}(1/m_i)\|_{\rm op}
                  \le1+|S-I| .$}\]

Apply the direct entropy theorem with \(\alpha=\sqrt\theta\). For infinitely many inputs take conditional expectations on increasing finite coordinate sets and rescale to restore the trace. Hypercontractivity gives fourth moment convergence. Use a slightly larger threshold below one and lower semicontinuity of relative entropy.

Two distinct questions remain after this reduction. First, why should a matrix that is usually close to the identity control entropy when it may be almost singular? We answer this by averaging a determinant along Gaussian rotations. Second, what if a whole family of correlated evaluations of the same polynomials is observed? For this problem the choice of \(U\) matters. We give a quadratic example, then a tensor decomposition and a bound for arbitrary linear measurements.

\hypertarget{sec-proof-3}{}

\hypertarget{sec-a-dimension-free-entropy-estimate-for-polynomial-vectors}{}

\section{A dimension-free entropy estimate for polynomial vectors}\label{a-dimension-free-entropy-estimate-for-polynomial-vectors}

The problem with a small exceptional set is that relative entropy can be arbitrarily large there. Inverting the matrix of derivatives everywhere is also too much to ask. Even a quadratic in one variable can have a critical point and an infinite inverse moment.

We need only the \emph{logarithms} of small singular values. Two devices give precisely this cost. First, rotate the Gaussian input toward an independent copy. A regularized determinant controls the whole singular spectrum on the rotation using estimates independent of matrix size. Second, as Gaussian noise is added, invert only the singular values that the current noise level can resolve.

Let \(X\) be a finite standard Gaussian vector, \(Y=Y(X)\) a polynomial vector of degree at most \(m\) in \(\mathbb R^d\), and \(U\) a matrix of polynomials of degree at most \(m-1\), with one row per output and one column per input. Assume \(\delta U=Y\), where \(\delta u=X\cdot u-\operatorname{div}u\) acts row by row. Write \(D\) for input differentiation, \(|\cdot|\) for Hilbert-Schmidt norm and \(\|\cdot\|_q\) for its \(L^q\) norm. Put

\[\adjustbox{max width=\linewidth}{$\displaystyle  S=U(DY)^\top,\qquad E=I-S,\qquad \epsilon^2=\mathbb E|E|^2 .$}\]

\begin{statementframe}

\textbf{Theorem.} For each \(0<\alpha<1\), if \(\epsilon\le\alpha\) and \(\|\|U\|_{\rm op}\|_4\le M\), then

\[\adjustbox{max width=\linewidth}{$\displaystyle            D_{\rm KL}(\mathcal L(Y)\Vert\gamma_d)
                 \le C_{m,\alpha}(1+\log(1+M))\epsilon^2 .                    \quad\text{({10})}$}\]

\end{statementframe}

Neither input nor output dimension occurs in the constants. No density or inverse moment is assumed. The conclusion concerns the original law. The smallness requirement matters, since the endpoint \(\epsilon=1\) permits \(U=Y=0\) in dimension one, with infinite relative entropy.

\hypertarget{sec-the-cost-of-singular-values}{}

\subsection{The cost of singular values}\label{the-cost-of-singular-values}

First consider any square random matrix \(S=I-E\) with polynomial entries of degree at most \(2m\). For its singular values \(\sigma_j\) put

\[\adjustbox{max width=\linewidth}{$\displaystyle  \ell(S)=\sum_j\left(\frac{\sigma_j^2-1}{2}-\log\sigma_j\right)
 =\tfrac12 |E|^2-\log\left|\det(I-E)\exp(\operatorname{tr}E)\right| .$}\]

We will show

\[\adjustbox{max width=\linewidth}{$\displaystyle                      \mathbb E\ell(S)\le C_{m,\alpha}\epsilon^2 .    \quad\text{({11})}$}\]

For \(\epsilon<1\) the determinant is not identically zero. Its logarithm is integrable in each fixed dimension. For the negative part, choose a coordinate along which the highest homogeneous part is nonzero. On every line parallel to it the leading coefficient is the same nonzero constant. Factor the one-variable polynomial and integrate the negative logarithms of distances to its roots against the bounded Gaussian density. Each costs at most an absolute constant. The positive part follows from polynomial growth. This argument only establishes integrability.

Let \(X'\) be an independent copy and \(E(z)=E(X\cos z+X'\sin z)\). The entire function

\[\adjustbox{max width=\linewidth}{$\displaystyle              f(z)=\det(I-E(z))\exp(\operatorname{tr}E(z))$}\]

obeys \(\log|f(z)|\le |E(z)|^2/2\) even for complex \(z\). Indeed \(\log|1-u|+\operatorname{Re}u\le |u|^2/2\), and the sum of squared moduli of eigenvalues is at most squared Hilbert-Schmidt norm. This cancellation of the linear term avoids a factor depending on dimension.

On the disk \(|z|\le12\) put \(B=\tfrac12\sup|E(z)|^2\). Then \(\mathbb E B\le C_m\epsilon^2\). In fact \(E(z)\) is a trigonometric polynomial of degree at most \(2m\). Cauchy-Schwarz on its Fourier series and Parseval bound that supremum by \(C_m\) times the real-circle average of \(|E|^2\), with expectation \(\epsilon^2\) for the average. The same bound holds on the disk centered at \(\pi/2\).

Here is the elementary analytic estimate we need. If \(g\) is analytic on the closed disk of radius 12, \(|g|\le1\) there and \(g(0)\ne0\), then

\[\adjustbox{max width=\linewidth}{$\displaystyle           \int_{-2}^2 -\log|g(t)|\,dt\le C(-\log|g(0)|).$}\]

Jensen\textquotesingle s formula bounds the number of zeros in the disk of radius six, counted with multiplicities, by \(C(-\log|g(0)|)\), using for instance an outer radius between nine and eleven avoiding zeros. Divide out their disk factors \(12(z-a)/(144-\bar a z)\). The quotient still has modulus at most one by the maximum principle. Its negative logarithmic modulus is nonnegative harmonic on the open disk of radius six, and at zero is at most \(-\log|g(0)|\). Harnack\textquotesingle s inequality bounds its integral as claimed. Each removed factor contributes at most an absolute constant by integrability of \(-\log|t-\operatorname{Re}a|\) near zero distance.

Apply this estimate to \(e^{-B} f\) at zero and also about \(\pi/2\) with the corresponding disk bound. At real \(t\) the cost is bounded by \(B-\log|f(t)|\) on each disk. Averaging over \(0\le t\le\pi/2\), then taking expectations and using rotation invariance, gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathbb E\ell(S)\le C_m\epsilon^2+
              C\mathbb E\min\{\ell(S(X)),\ell(S(X'))\}.$}\]

The coefficient of the minimum is absolute. If \(|E(X)|\le1/2\), all singular values are in \([1/2,3/2]\) and \(\ell(S(X))\le C|E(X)|^2\) by Taylor\textquotesingle s theorem and \(\sum_j(\sigma_j-1)^2\le|E(X)|^2\). The latter follows from \(\operatorname{tr}S\le\sum_j\sigma_j\). Otherwise bound the minimum by the independent second cost. Thus the last expectation is at most \(C\epsilon^2+4\epsilon^2\mathbb E\ell(S)\). Absorb for small absolute \(\epsilon\).

To reach every fixed \(\alpha<1\), it remains to bound the expectation by a constant depending only on \(m,\alpha\) for \(\epsilon\) above this small absolute cutoff. The same rotation proves this. Write \(p(T)=\Pr(\ell(S)>T)\). The integral estimate on each arc gives, for \(A>0\) and \(T\ge1\),

\[\adjustbox{max width=\linewidth}{$\displaystyle                 p(AT)\le p(T)^2+C_m/A .$}\]

Indeed if either endpoint costs at most \(T\), the arc average is at most \(C(T+B+B')\) for the two disk bounds \(B,B'\). Apply Markov\textquotesingle s inequality for the uniform angle and average over both inputs. The excluded pair of endpoints has probability \(p(T)^2\). Take \(\beta=(1+\alpha)/2\). On \(|E|\le\beta\) the same Taylor bound gives \(\ell(S)\le C_\beta\). Thus for \(T_0\) large enough \(p(T_0)\le\alpha^2/\beta^2<1\). For any fixed small \(\eta>0\) choose a finite number of squarings sending this upper bound below \(\eta/2\). By continuity, taking \(A\) sufficiently large sends the iterated bound with additive error below \(\eta\). We obtain \(T=T(m,\alpha,\eta)\) with \(p(T)\le\eta\). Independence now gives \(\mathbb E\min(\ell(S(X)),\ell(S(X')))\le T+\eta\mathbb E\ell(S)\). Absorbing for sufficiently small absolute \(\eta\) proves (11).

\hypertarget{sec-invert-at-the-scale-of-the-noise}{}

\subsection{Invert at the scale of the noise}\label{invert-at-the-scale-of-the-noise}

Let \(a=e^{-t}\), \(b=\sqrt{1-a^2}\), \(Z\) a fresh independent standard Gaussian in output space and \(Y_t=aY+bZ\). Write \(\nu_t\) for its law. For a smooth bounded test \(u\) with bounded derivatives,

\[\adjustbox{max width=\linewidth}{$\displaystyle        \nu_t(\nabla u-xu)=a^2\mathbb E[E\nabla u(Y_t)] .$}\]

This is Gaussian integration by parts, using the divergence identity for \(Y\). For \(0<t<t_0=(1+M)^{-4}\) set \(\lambda=t^{1/8}\), and split

\[\adjustbox{max width=\linewidth}{$\displaystyle  W=E S^\top(SS^\top+\lambda^2 I)^{-1},\qquad
 R=E-WS=E\,\lambda^2(S^\top S+\lambda^2 I)^{-1}.$}\]

For \(t\ge t_0\) simply use \(W=0\) and \(R=E\). Transfer the first part to the input Gaussian and the remainder to the added noise. This gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \nu_t(\nabla u-xu)=\mathbb E[T_t u(Y_t)],\qquad
 T_t=a\,\delta(WU)+(a^2/b)R Z.                                  \quad\text{({12})}$}\]

We claim \(\int_0^\infty\mathbb E|T_t|^2\,dt\le C_{m,\alpha}(1+\log(1+M))\epsilon^2\). For the first term,

\[\adjustbox{max width=\linewidth}{$\displaystyle  |W|\le |E|/\lambda,\qquad
 |DW|\le C(\lambda^{-1}+|E|\lambda^{-2})|DS|.$}\]

Indeed the regularized inverse \(P=S^\top(SS^\top+\lambda^2 I)^{-1}\) has operator norm at most \(1/\lambda\). Its derivative in direction \(H\) is \((I-PS)H^\top(SS^\top+\lambda^2 I)^{-1}-PHP\), of norm at most \(2|H|/\lambda^2\).

Hypercontractivity and the degree bound give \(\|E\|_8+\|DS\|_8\le C_m\epsilon\), using the Hermite expansion to bound \(\|DS\|_2\). The matrix \(DU\) with one row per output and the two input slots as columns satisfies \(\|\|DU\|_{\rm op}\|_4\le C_m M\). Indeed differentiating \(U(X\cos t+X'\sin t)\) at zero expresses \(DU[X']\) as a fixed linear combination of \(2m+1\) equally spaced evaluations by Fourier inversion. Each has the law of \(U\). The row Gram matrix of \(DU\) is the conditional expectation of \(DU[X']DU[X']^\top\) given \(X\), so Jensen gives the bound. Consequently

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 |D(WU)|&\le |DW|\|U\|_{\rm op}+|W|\|DU\|_{\rm op},\\
 \|\delta(WU)\|_2^2&\le\|WU\|_2^2+\|D(WU)\|_2^2
                   \le C_m M^2\epsilon^2\lambda^{-4}.
 \end{aligned}$}\]

The divergence inequality follows by commuting Gaussian derivatives with their adjoints. The last step uses Holder\textquotesingle s inequality. Now \(M^2\int_0^{t_0}t^{-1/2}dt=2M^2/(1+M)^2\le2\).

For the noise term condition on \(X\), so the squared cost before its scalar factor is \(|R|^2\). For \(t\ge t_0\) use \(R=E\) and \(\int_{t_0}^\infty a^4/b^2\,dt\le C(1+\log(1+M))\). For \(0<t<t_0\) charge at most \(16\lambda^4 |E|^2\) for right singular vectors with \(\sigma_j\ge1/2\). For a unit right singular vector \(v_j\) with smaller singular value, \(|Ev_j|\le1+\sigma_j\le3/2\), and

\[\adjustbox{max width=\linewidth}{$\displaystyle  \int_0^1 \left(\frac{t^{1/4}}{\sigma_j^2+t^{1/4}}\right)^2
                      \frac{dt}{t}\le C(1+|\log\sigma_j|).$}\]

Split at \(t=\sigma_j^8\). Since \(a^4/b^2\le C/t\) on this interval, (11) bounds the total cost. Indeed \(1+|\log\sigma|\) is bounded by a constant times \((\sigma^2-1)/2-\log\sigma\) on \((0,1/2)\). This proves the integral claim.

Finally let \(P_t\) be the Ornstein-Uhlenbeck semigroup with generator \(L=\Delta-x\cdot\nabla\). For a smooth bounded \(h\) with bounded derivatives put \(u_t=\log P_t e^h\). Differentiate \(\nu_t u_t\) using \(\partial_t u_t=L u_t+|\nabla u_t|^2\) and apply (12) componentwise to \(\nabla u_t\). This gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{d}{dt}\nu_t u_t
 = 2\mathbb E[T_t\cdot\nabla u_t(Y_t)]+\nu_t|\nabla u_t|^2
 \ge-\mathbb E|T_t|^2 .$}\]

Integrating from zero to infinity bounds \(\mathbb E h(Y)-\log\gamma_d e^h\) by the integral claim. Smooth compactly supported tests suffice in the variational formula for entropy by approximation. This proves (10).

\hypertarget{sec-proof-4}{}

\hypertarget{sec-how-to-use-an-approximation-that-only-controls-total-variation}{}

\section{How to use an approximation that only controls total variation}\label{how-to-use-an-approximation-that-only-controls-total-variation}

A tiny change of mass can carry arbitrarily large entropy. For the polynomial laws considered here we can nevertheless turn an exponentially accurate total variation approximation into an exponentially accurate relative entropy estimate. The comparison below is one-sided. All derivative bounds fall on the original law, leaving the approximating law free of smoothness assumptions.

Let \(\mu\) be the law of \(F\) of identity covariance and maximal order \(m\ge2\) as above. Assume \(\kappa\) sufficiently small. Use \(\gamma\) for standard Gaussian measure and the variation norm dual to tests bounded by one. Put \(R=\kappa^{-1/(2m-2)}\), with the zero case interpreted by continuity. Write \(D(\mu)\) for entropy relative to \(\gamma\). Let \(P_t\) be the Ornstein-Uhlenbeck semigroup, \(\mu_t=\mu P_t\) and \(I(\mu_t)\) the integral under \(\mu_t\) of the squared relative log density gradient.

\begin{statementframe}

\textbf{Lemma.} For \(0<u<1/2\) the entropy and variation lost at short times satisfy

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 0\le D(\mu)-D(\mu_u)&\le C_m(\kappa\sqrt u+e^{-c_m R}),\\
 \|\mu-\mu_{2u}\|_{\rm var}^2&\le 2(D(\mu)-D(\mu_u)).
 \end{aligned}$}\]

\end{statementframe}

\begin{statementframe}

\textbf{Comparison theorem.} For any probability measure \(\nu\) of finite relative entropy, putting \(\delta=\|\mu-\nu\|_{\rm var}\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  D(\mu)-D(\nu)\le C_m\left(
    \kappa\sqrt u+ e^{-c_m R}+
    \sqrt{\kappa\delta}\log(2/u)\right).$}\]

\end{statementframe}

\hypertarget{sec-very-little-noise}{}

\subsection{Very little noise}\label{very-little-noise}

We use the Gaussian entropy dissipation identity

\[\adjustbox{max width=\linewidth}{$\displaystyle               D(\mu_s)-D(\mu_t)=\int_s^t I(\mu_v)\,dv
                       \qquad (0\le s<t).$}\]

This is the relative de Bruijn identity, with generator \(\Delta-x\cdot\nabla\). It follows at positive times by differentiation and Gaussian integration by parts, first with truncated log densities. The limit at zero follows by lower semicontinuity and contraction. At infinity the entropy tends to zero by the Gaussian logarithmic Sobolev inequality. The identity applies to either initial law of finite entropy.

Set \(S=U(DF)^\top\), \(U_i=DF_i/m_i\) and \(H=S-I\). We have \(\|H\|_2\le\sqrt\kappa\) and \(H\) has degree at most \(2m-2\). Hence \(\Pr(|H|>1/2)\le C_m e^{-c_m R}\) by taking a sufficiently small constant times \(R\) as the moment in hypercontractivity. We also have \(\|\ell(S)\|_2\le C_m\kappa\) for the logarithmic singular value cost in the determinant proof. To see this, use \(L^2\) norm in the angle in the analytic estimate there. The log of each removed disk factor has uniformly bounded \(L^2\) norm on the segment, by integrability of the squared logarithm, so the triangle inequality gives the same bound. The disk supremum has \(L^2\) norm at most \(C_m\kappa\) by the Fourier bound and hypercontractivity. The minimum of the two endpoint costs has \(L^2\) norm at most \(C_m\kappa+2\sqrt\kappa\,\|\ell(S)\|_2\) by splitting at \(|H|=1/2\) and independence. The squared logarithm is integrable in fixed dimension by the same line argument. Absorb the last term for small \(\kappa\).

Use the direct entropy proof with \(\lambda=t^{1/8}\) for \(0<t<u\). The conditional expectation of its vector \(T_t\) given the output is the negative relative score by integration by parts. Integrating the divergence cost gives \(C_m\kappa\int_0^u t^{-1/2}dt\). The noise cost for singular values at least \(1/2\) has the same bound. The cost of smaller singular values is at most \(C\mathbb E[\ell(S)\mathbf1_{|H|>1/2}]\le C_m e^{-c_m R}\) by Cauchy-Schwarz. This proves the first inequality for finite inputs. For the second, apply the entropy chain rule to the joint laws \(\mu(dx)P_u(x,dy)\) and \(\gamma(dx)P_u(x,dy)\). In the latter the reverse conditional law is \(P_u(y,dx)\) by reversibility. Thus the entropy from the first joint law to \(\mu_u(dy)P_u(y,dx)\) equals \(D(\mu)-D(\mu_u)\). Project onto \(x\) and use Pinsker\textquotesingle s inequality.

\hypertarget{sec-compare-the-two-flows}{}

\subsection{Compare the two flows}\label{compare-the-two-flows}

Write \(p_t=d\mu_t/d\gamma\), \(f_t=\sqrt{p_t}\) and \(g_t=\sqrt{d\nu_t/d\gamma}\). We claim

\[\adjustbox{max width=\linewidth}{$\displaystyle              \|L f_t\|_{L^2(\gamma)}
                     \le C_m\sqrt\kappa\,\frac{e^{-2t}}{1-e^{-2t}} .$}\]

Indeed put \(a=e^{-t}\), \(b=\sqrt{1-a^2}\) and \(F_t=aF+bZ\) for an independent standard normal \(Z\). The discrepancy formula, followed by integration in \(Z\) once and twice respectively, gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 \nabla\log p_t(F_t)&=(a^2/b)\mathbb E[H Z\mid F_t],\\
 (L p_t/p_t)(F_t)&=-(a^2/b^2)\mathbb E[H:(ZZ^\top-I)\mid F_t].
 \end{aligned}$}\]

For the second line apply the vector formula to the components of a test gradient and use self-adjointness of \(L\). The signs correspond to \(H=S-I\). Conditional Jensen, Gaussian moments and hypercontractivity bound the fourth norm of the first line by \(C_m\sqrt\kappa\,a^2/b\) and the second norm of the second by \(C\sqrt\kappa\,a^2/b^2\). The claim follows from

\[\adjustbox{max width=\linewidth}{$\displaystyle              L f_t=f_t\big((L p_t)/(2p_t)-|\nabla\log p_t|^2/4\big).$}\]

The calculations hold for strictly positive smooth densities at positive time. The first bound puts \(f_t\) in the Gaussian first Sobolev space and the displayed \(L^2\) generator bound justifies integration against any first Sobolev test by density of smooth compactly supported functions.

For almost every \(t>0\), both square roots have square-integrable gradients. The elementary inequality \(|x|^2-|y|^2\le2x\cdot(x-y)\) gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  I(\mu_t)-I(\nu_t)
 \le 8\langle-L f_t,f_t-g_t\rangle
 \le 8\|L f_t\|_2\sqrt\delta .$}\]

The square-root distance is bounded using contraction of variation. Integrate from \(u\) to infinity and use \(D(\nu_u)\le D(\nu)\). The first estimate handles the remaining time interval.

For countably many inputs, the positive-time comparison holds directly by the discrepancy formula. For the small-time argument apply the finite-input integral bound to truncations with restored covariance. At each positive time relative Fisher information is lower semicontinuous under weak convergence, by its variational expression as the supremum over smooth compactly supported vector fields \(v\) of the integral of \(2(\operatorname{div}v-x\cdot v)-|v|^2\). Fatou and entropy dissipation pass the bound to the limit.

\hypertarget{sec-proof-5}{}

\hypertarget{sec-from-the-fourth-moment-to-a-growing-hermite-expansion}{}

\section{From the fourth moment to a growing Hermite expansion}\label{from-the-fourth-moment-to-a-growing-hermite-expansion}

Take covariance \(I_d\) and orders \(1\le m_i\le m\), with \(m\ge2\). We write \(\mu\) for the law of \(F\), \(\gamma\) for standard Gaussian measure and

\[\adjustbox{max width=\linewidth}{$\displaystyle  G_j(x)=\sum_{|\alpha|=j}\frac{\mathbb E H_\alpha(F)}{\alpha!}H_\alpha(x),
 \qquad P_n=\sum_{0\le j<n}G_j .$}\]

The polynomials are products of probabilists\textquotesingle{} Hermites, so \(G_0=1\) and \(G_1=G_2=0\). The norm on signed measures below is the supremum against functions bounded by one in absolute value.

\begin{statementframe}

\textbf{Theorem.} Given any \(0<\theta<1\), there is \(c=c(m,\theta)>0\) such that for all \(n\ge1\) with \(\sqrt\kappa\, n^{m-1}\le c\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|\mu-P_n\gamma\|_{\rm var}\le C_m e^{-c n},\qquad
 \|G_j\|_{L^2(\gamma)}\le
 \left[C_m(\sqrt\kappa\,j^{m-1})^{1/(2m)}\right]^j\le\theta^j
 \quad (1\le j\le n).$}\]

\end{statementframe}

Decreasing \(c\) is allowed. The constants do not depend on the dimension. One may choose the geometric factor as small as desired by shortening the range by a constant factor.

The main issue is a derivative that can be used many times. A direct estimate loses a constant at every use. Instead distinguish whether a contraction uses every slot of the new kernel. A partial contraction is small. A full one can be large but consumes Hermite degree. Thus each long calculation must pay for many small factors.

\hypertarget{sec-the-contraction-bound}{}

\subsection{The contraction bound}\label{the-contraction-bound}

Write \(F_i=I_{m_i}(f_i)\) for symmetric tensors, using \(\mathbb E I_p(f)^2=p!|f|^2\). Explicitly, \(I_p(v^{\otimes p})\) is the \(p\)th derivative at zero of \(\exp(t X(v)-t^2|v|^2/2)\) for the Gaussian input \(X\). For later use, multiplication of the generating functions and polarization give

\[\adjustbox{max width=\linewidth}{$\displaystyle  I_p(f)I_l(g)=\sum_{r=0}^{\min(p,l)}
 r!\binom pr\binom lr I_{p+l-2r}(\operatorname{Sym}(f\otimes_r g)).$}\]

The subscript \(r\) means summing over \(r\) paired input slots. The exponential factor produced by the multiplication is \(\exp(ts\langle v,w\rangle)\) for pure powers \(v,w\), proving the formula.

The squared norm of the top term in the product of two coordinates is the sum over permutations of the inner products of their tensor product with its permutations. A permutation exchanging \(r\) slots contributes \(|f_i\otimes_r f_j|^2\), by contracting the unexchanged slots first. No exchange contributes a total of one. When the orders agree, exchanging all slots contributes \(\mathbf1_{i=j}\) and the constant term of the product contributes another \(\mathbf1_{i=j}\). Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_{i,j}\sum_{\substack{1\le r\le\min(m_i,m_j)\\2r<m_i+m_j}}
                  |f_i\otimes_r f_j|^2\le\kappa.$}\]

In particular, for any order \(p\) and \(1\le r<p\), use the kernels of order \(p\) as a single matrix, from \(r\) input slots to the remaining slots and the output label. Its operator norm is at most \(\kappa^{1/4}\). Indeed the sum of fourth powers of its singular values is the corresponding sum of squared contraction norms.

\hypertarget{sec-a-derivative-with-a-budget-of-degrees}{}

\subsection{A derivative with a budget of degrees}\label{a-derivative-with-a-budget-of-degrees}

Let \(B=DF\), \(U_i=DF_i/m_i\), \(H=UB^\top-I\), and put \(Y_\rho=\rho F+\sqrt{1-\rho^2}Z\) with \(Z\) an independent standard Gaussian. For smooth bounded tests \(h\) with bounded derivatives put \(f(\rho)=\mathbb E h(Y_\rho)\). For a tensor polynomial \(A\) of the original inputs, Gaussian integration by parts yields

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{d}{d\rho}\mathbb E[A:\nabla^j h(Y_\rho)]
  =\mathbb E[(U D A):\nabla^{j+1} h(Y_\rho)]
       +\rho\,\mathbb E[(A\otimes H):\nabla^{j+2}h(Y_\rho)].$}\]

The first operation pairs the derivative of \(A\) with a row of \(U\). The second comes from the derivative landing on the test, after subtracting the identity from integration in \(Z\). Slot order does not matter against the symmetric derivative.

Fix \(k\le n\), set \(\beta=\sqrt\kappa\,k^{m-1}\le1\) and work in \(L^2\) of the input, using Hilbert-Schmidt norms on arrays. Throughout \(k\) differentiations the degree of every coefficient is at most \(2mk\). For such coefficients

\[\adjustbox{max width=\linewidth}{$\displaystyle           \|\,|H|\,|A|\,\|_2\le C_m\beta\|A\|_2.$}\]

Indeed use Hölder exponents \(4k\) and \(4k/(2k-1)\) on the factors of the \(L^2\) product. Hypercontractivity costs \((4k-1)^{m-1}\) for \(H\) and at most \(((2k+1)/(2k-1))^{mk}\) for \(A\). Apply the scalar estimates componentwise and use the triangle inequality on squares. We used \(\|H\|_2\le\sqrt\kappa\).

The first operation costs at most \(C_m\sqrt k\) since \(\|U\|_{\rm op}^2\le1+|H|\) and \(\|DA\|_2^2\le2mk\|A\|_2^2\) by orthogonality of input degrees. Split this operation by new order \(p\) and number \(r\) of contracted slots, counting the derivative slot. On \(A=I_l(g)\) its \((p,r)\) term has coefficients

\[\adjustbox{max width=\linewidth}{$\displaystyle  l(r-1)!\binom{p-1}{r-1}\binom{l-1}{r-1}
        I_{l+p-2r}(\operatorname{Sym}(g\otimes_r f_i)),
        \qquad m_i=p .$}\]

Use only \(1\le r\le\min(p,l)\). For fixed \(p,r\) the different \(l\) give orthogonal output orders. Each individual operation therefore costs at most \(C_m\sqrt k\), since for one input order we have just projected the full result to a set of labels and a Hermite degree. For \(r<p\), the matrix bound improves the cost to

\[\adjustbox{max width=\linewidth}{$\displaystyle  C_m\, l^r\sqrt{\frac{(l+p-2r)!}{l!}}\,\kappa^{1/4}
 \le C_m k^{p/2}\kappa^{1/4}\le C_m\sqrt k\,\sqrt\beta .$}\]

If \(r=p\) the input degree decreases by \(p\). The constant term of \(A\) gives zero in this operation.

\hypertarget{sec-sum-the-differentiated-terms}{}

\subsection{Sum the differentiated terms}\label{sum-the-differentiated-terms}

In a term of the \(k\)th derivative let \(u\) count partial contractions, \(v\) full contractions, \(q\) multiplications by \(H\) and \(r\) differentiations of explicit powers of \(\rho\). Put \(p=u+v\), so \(k=p+q+r\), \(r\le q\) and the final test derivative has order \(j=p+2q\). Each explicit differentiation costs at most \(k\). Starting at degree zero, the maximal remaining input degree is \((m-2)u-v+(2m-2)q\). Hence a nonzero term requires

\[\adjustbox{max width=\linewidth}{$\displaystyle             k\le(m-1)u+2m q,\qquad u/2+q\ge k/(2m).$}\]

It is enough to count operations, without expanding by input order at every step. The number of choices per step is bounded solely in terms of \(m\).

Condition on the original inputs and integrate in \(Z\). Hermite orthogonality gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \left|\mathbb E_Z\nabla^j h(Y_\rho)\right|
             \le\sqrt{j!}\,(1-\rho^2)^{-j/2}\|h\|_\infty .$}\]

At \(\rho=0\) we may use \(\|h\|_{L^2(\gamma)}\) instead. Since \(j\le2k\), \(p/2+r+j/2=k\) and \(k!\ge(k/e)^k\), the estimates give

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{(1-\rho)^k}{k!}|f^{(k)}(\rho)|
       \le (C_m\beta^{1/(2m)})^k\|h\|_\infty,\qquad 0\le\rho<1 .$}\]

At zero the coefficient \(f^{(k)}(0)/k!\) equals \(\int h G_k\,d\gamma\) by differentiating the conditional Gaussian density or the Hermite generating function. The improved test norm there proves the assertion for \(G_k\) by duality.

\hypertarget{sec-approach-the-endpoint}{}

\subsection{Approach the endpoint}\label{approach-the-endpoint}

Take \(\theta\le1/2\) by reducing \(c\) if necessary. Taylor\textquotesingle s integral remainder at \(s<1\) is bounded by

\[\adjustbox{max width=\linewidth}{$\displaystyle  n\theta^n\|h\|_\infty\int_0^s\frac{(s-u)^{n-1}}{(1-u)^n}\,du
 \le n\theta^n\|h\|_\infty\log\frac1{1-s}.$}\]

Replacing \(s\) by one in the polynomial costs at most \(C(1-s)\|h\|_\infty\). For the actual law, apply the short-time bound from the preceding entropy comparison. With \(s=e^{-2t}\) that bound gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|\mu-\mathcal L(Y_s)\|_{\rm var}\le C_m t^{1/4}+C_m e^{-c_m n}.$}\]

Take \(t=e^{-n}/4\) and use smooth approximation of bounded tests against finite measures. This proves the theorem. All the estimates can first be made on finite-dimensional projections of the inputs, restoring orthonormality within each order. For fixed \(d,n\) the coefficients converge by hypercontractivity, and a factor of two in the smallness condition absorbs the approximation.

\hypertarget{sec-proof-6}{}

\hypertarget{sec-a-finite-moment-formula-at-exponential-accuracy}{}

\section{A finite moment formula at exponential accuracy}\label{a-finite-moment-formula-at-exponential-accuracy}

Let \(\Phi(x)=x\log x\) for \(x>0\) and zero otherwise. For the same vector of identity covariance and maximal order \(m\), use \(P_n\) as above. Define a positive density relative to \(\gamma\) by

\[\adjustbox{max width=\linewidth}{$\displaystyle                q_n=\frac{\max(P_n,e^{-n})}{\int\max(P_n,e^{-n})\,d\gamma}.$}\]

This is a function of a polynomial, not necessarily a polynomial. Its normalizing constant depends only on the identified coefficients and the Gaussian measure.

\begin{statementframe}

\textbf{Theorem.} There are constants depending only on \(m\) such that for \(n\ge1\) and \(\sqrt\kappa\, n^{m-1}\le c_m\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_{\rm KL}(\mu\Vert q_n\gamma)+
 \left|D(\mu)-\int\Phi(P_n)\,d\gamma\right|\le C_m e^{-c_m n}.$}\]

\end{statementframe}

All moments used have order below \(n\). The statement bounds an approximation error and gives no efficient algorithm for high-dimensional Gaussian integration.

\textbf{Proof.} Write \(Q=q_n\gamma\). Clipping and normalizing cost \(O_m(e^{-c_m n})\) in variation, since the negative mass of the signed approximation is at most its variation error against \(\mu\). The integral before normalizing is between one and \(1+O_m(e^{-c_m n})\). The coefficient estimate gives \(\|q_n\|_{L^2(\gamma)}\le C_m\). Thus \(|D(Q)-\int\Phi(P_n)\,d\gamma|\le C_m e^{-c_m n}\) by direct substitution, reducing the exponent to absorb \(n\).

In the entropy comparison use \(u=e^{-n}\) and \(R\ge c_m n\). This gives \(D(\mu)-D(Q)\le C_m e^{-c_m n}\). In the other direction compare the expectations of \(\log q_n\). This function is bounded below by \(-n-C_m\). Truncate it above at \(n\). Its lost integral against \(Q\) is bounded by \(C e^{-n/2}\int q_n^2\,d\gamma\) since \(\log x\le C\sqrt x\). Therefore

\[\adjustbox{max width=\linewidth}{$\displaystyle             \int\log q_n\,d\mu\ge D(Q)-C_m e^{-c_m n}.$}\]

The left side is finite by polynomial growth and moments. Subtract it from \(D(\mu)\) and use nonnegativity of relative entropy to prove both claims.

\hypertarget{sec-extract-a-relative-estimate}{}

\subsection{Extract a relative estimate}\label{extract-a-relative-estimate}

For \(S_n=\|P_n-1\|_{L^2(\gamma)}\), one has uniformly

\[\adjustbox{max width=\linewidth}{$\displaystyle             D(\mu)=\tfrac12 S_n^2+
                      O_m(S_n^{5/2}+e^{-c_m n}).$}\]

Indeed \(|\Phi(1+v)-v-v^2/2|\le C|v|^3\) for every real \(v\), by Taylor\textquotesingle s formula near zero and elementary growth elsewhere. For \(j\ge1\) the coefficient bound with sufficiently small fixed \(\theta\) gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|G_j\|_3\le 2^{j/2}\|G_j\|_2
       \le 2^{j/2} S_n^{5/6}\theta^{j/6}\qquad (j<n).$}\]

Sum and use \(\int(P_n-1)\,d\gamma=0\). Also \(S_n\to0\) uniformly as \(\kappa\to0\) by geometric domination and the fixed-degree bounds.

For \(n>4\) the order-four component alone gives \(S_n^2\ge\kappa^2/(24d^2)\) since summing the \(i,i,j,j\) entries of the fourth Hermite mean gives \(\kappa\). Thus taking \(n\) a sufficiently small fixed multiple of \(R\) gives

\[\adjustbox{max width=\linewidth}{$\displaystyle               D(\mu)\sim\tfrac12 S_n^2
              \qquad\text{if }\quad
              \log d=o(\kappa^{-1/(2m-2)}),\quad \kappa\downarrow0 .$}\]

The restriction on \(d\) here is sufficient for a relative estimate. The additive estimate requires no such restriction.

\hypertarget{sec-proof-7}{}

\hypertarget{sec-how-many-moments-are-necessary-when-dimension-grows}{}

\section{How many moments are necessary when dimension grows?}\label{how-many-moments-are-necessary-when-dimension-grows}

The dimension factor in a moment bound raises a natural question. Can the full fourth cumulant tensor replace the squared radial excess in an entropy estimate? For mixed orders even several additional tensors can miss dependence at this scale.

Fix any nonempty finite set of allowed orders, with minimum \(s\) and maximum \(m\ge2\). Keep identity covariance. Put \(h=\max(2,\lceil m/s\rceil)\). For each \(j\) let \(C_j\) be the tensor of joint cumulants, defined by the derivatives at zero of the formal log moment series. No analytic moment generating function is assumed. Put

\[\adjustbox{max width=\linewidth}{$\displaystyle              W_b=\sum_{j=3}^b |C_j|^2/j! .$}\]

The squared norm sums over all ordered tuples of output indices. Throughout, \(D\) is the entropy of the law relative to standard normal.

\begin{statementframe}

\textbf{Theorem.} For each integer \(k\ge2\), uniformly for sufficiently small \(\kappa\),

\[\adjustbox{max width=\linewidth}{$\displaystyle        D=\tfrac12 W_{kh}+
           O_{m,k}\left(W_{kh}^{3/2}+\kappa^{k+1/2}\right).$}\]

\end{statementframe}

For \(k=1\) the corresponding estimate is \(D=\tfrac12 W_{m+1}+O_m(W_{m+1}^{3/2}+\kappa^2)\). In all cases \(W_b\le C_{m,b} D\) for any fixed \(b\). In particular \(D=o(\kappa^2)\) exactly when every cumulant tensor of orders three through \(2h\) has norm \(o(\kappa)\). No shorter initial list has this property in arbitrary dimension, even if only the two extreme orders are used.

For example, for \(d=O(\kappa^{-A})\) and fixed \(A\ge0\), take an integer \(k\ge2\) with \(k+1/2>2+2A\). Then \(D\sim W_{kh}/2\) as \(\kappa\downarrow0\), since \(|C_4|\ge\kappa/d\). Thus a fixed list of moments gives relative accuracy even at polynomially growing dimension.

\hypertarget{sec-count-disjoint-edges}{}

\subsection{Count disjoint edges}\label{count-disjoint-edges}

In a joint moment put one vertex at each kernel and join its slots in pairs to slots at other vertices. This rule follows by taking expectations of the product of the Hermite generating functions. Cumulants keep precisely the connected diagrams, since every diagram splits uniquely over the partition into its connected components, the moment-cumulant identity. The labels of the vertices are fixed. We estimate each tensor over all assignments of output indices of the specified orders, then sum over the boundedly many order patterns at each fixed degree.

A connected diagram with \(v\ge3\) vertices has a matching of size at least \(\lceil(v-1)/m\rceil\). Indeed its spanning tree has a vertex cover as small as a maximum matching. To see this, remove a leaf and its neighbor, keep the edge in the matching and the neighbor in the cover, and iterate on the remaining forest after ignoring isolated vertices. Each cover vertex accounts for at most \(m\) tree edges.

A matching of size \(l\) bounds the tensor norm by \(\kappa^{l/2}\). Contract all edges within each matched pair first. The contraction estimate gives at most \(\sqrt\kappa\) per pair, even if the lower order is fully used. Exhausting both ends is impossible by connectedness. Join the resulting arrays along all their shared slots, taking tensor products if they have no shared slot. Append each remaining vertex adjacent to the growing union, contracting all its slots to earlier vertices at once. A proper nonempty set of slots costs at most \(\kappa^{1/4}\) in operator norm and the full set costs at most one by orthogonality within its order. These estimates retain every output index. Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle              |C_v|\le C_{m,v}\kappa^{\lceil(v-1)/m\rceil/2}.$}\]

For \(v>kh\) and \(k\ge2\) we claim the sharper estimate

\[\adjustbox{max width=\linewidth}{$\displaystyle                  |C_v|\le C_{m,v}\kappa^{k/2+1/4}.$}\]

Work in the simple graph obtained by ignoring edge multiplicities. A matching of size \(k+1\) suffices. A maximum matching of size one is impossible, since a connected graph on at least five vertices with no disjoint edges is a star and has at most \(1+\lfloor m/s\rfloor\le2h\) vertices. Suppose the maximum size is \(2\le l\le k\).

Choose a maximum matching leaving as many nonleaves uncovered as possible, and subject to this, as many uncovered vertices meeting two different matched pairs as possible. Uncovered vertices are independent. If an uncovered nonleaf has both neighbors in just one pair, these three vertices form a triangle. By connectedness an endpoint of the pair has an edge leaving the triangle. Match the other endpoint to the uncovered vertex instead. The newly uncovered endpoint meets two pairs since an edge to another uncovered vertex would contradict maximality. No other uncovered vertex met either endpoint, since one could then replace the original pair by two disjoint edges. This improves the choice, a contradiction.

Every uncovered leaf has a neighbor matched to another leaf. Otherwise exchanging this matched edge for the leaf edge would expose another nonleaf. Group each such center with all its leaves. A center has at least one slot going to a nonleaf by connectedness and the existence of two disjoint edges. Each leaf consumes at least \(s\) slots, so this group has size at most \(1+\lfloor(m-1)/s\rfloor\le h\). Each remaining matched pair covers two vertices. Thus the number \(g\) of uncovered nonleaves satisfies

\[\adjustbox{max width=\linewidth}{$\displaystyle                 g\ge v-lh>h(k-l)\ge2(k-l).$}\]

After contracting the matched pairs internally, attach each uncovered nonleaf to just one of its neighboring pairs using all edges to that pair. Since the uncovered vertices are independent and each of these nonleaves meets another pair, every such operation is a partial contraction. It costs at most \(\kappa^{1/4}\). Join the resulting arrays and append the leaves as before. This gives the bound since \(l/2+g/4\ge k/2+1/4\).

\hypertarget{sec-convert-the-count-into-entropy}{}

\subsection{Convert the count into entropy}\label{convert-the-count-into-entropy}

Write \(M_j=\mathbb E\mathcal H_j(F)\) for the mean Hermite tensor, namely the derivatives at zero of the expected generating function with the quadratic Gaussian exponent removed. Then \(\|G_j\|_2^2=|M_j|^2/j!\) and \(M_j\) is the sum over partitions into blocks of size at least three of products of the corresponding cumulants. Indeed the formal log of that generating function has only the cumulants of orders at least three. Tensor products multiply norms.

Set \(b=kh\), \(\xi=\kappa^{k/2+1/4}\) for \(k\ge2\), and \(b=m+1\), \(\xi=\kappa\) for \(k=1\). For any fixed \(J>b\) the preceding bounds imply, uniformly through degree \(J\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_j=C_j+O_{m,J}(W_b)\quad(3\le j\le b),\qquad
 |M_j|\le C_{m,J}(W_b+\xi)\quad(b<j\le J).$}\]

Every product of two or more low cumulants contributes at most \(C_{m,J}W_b\), and a higher cumulant costs \(O_{m,J}(\xi)\).

Take \(n\) proportional to \(R=\kappa^{-1/(2m-2)}\) in the moment formula with a sufficiently small constant. The tail after \(J\) in \(L^3(\gamma)\) is \(O_{m,J}(\kappa^{(J+1)/(4m)})\). Indeed multiply the coefficient estimate by \(2^{j/2}\) and write it as \([C_m(j/R)^{(m-1)/(2m)}]^j\). Take \(J+1\) factors at this value and bound the others by \(1/2\). The resulting geometric sum with a fixed polynomial weight gives the stated rate. Fix \(J\) large enough that this is \(O_{m,k}(\xi)\). Consequently

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 \|P_n-1\|_3&\le C_{m,k}(\sqrt{W_b}+\xi),\\
 \|P_n-1\|_2^2&= W_b+O_{m,k}(W_b^{3/2}+\xi^2).
 \end{aligned}$}\]

Use the cubic Taylor remainder for \(\Phi\) in the entropy formula. This proves the asserted expansions.

To see \(W_b\le C_{m,b}D\) for every fixed \(b\), test against each \(G_j/\|G_j\|_2\) of nonzero norm at \(3\le j\le b\). These tests have Gaussian mean zero, expectation \(\|G_j\|_2\) under \(\mu\), and bounded second moment under either law. For the last claim expand the square in Hermites through degree \(2b\) and apply Cauchy-Schwarz against \(P_{2b+1}\), using hypercontractivity and the coefficient bound. With densities relative to a common measure, factor their difference as a difference of square roots times a sum of square roots. Cauchy-Schwarz bounds \(\|G_j\|_2^2\) by a constant times squared Hellinger distance, hence by \(C_{m,b}D\). Taking the formal logarithm expresses each \(C_j\) as a bounded sum of products of the \(M_l\), so \(W_b\le C_{m,b}D\).

\hypertarget{sec-a-polynomial-accurate-to-any-fixed-power}{}

\subsection{A polynomial accurate to any fixed power}\label{a-polynomial-accurate-to-any-fixed-power}

There is a distinction between identifying the leading term and computing entropy to additive error \(o(\kappa^2)\). For example, \(W_{2h}^{3/2}\) can exceed that error. We now give an explicit polynomial in the cumulants through order \(kh\) with error \(O_{m,k}(\kappa^{k+1/2})\) for every integer \(k\ge2\). Thus the same cutoff works for the stronger task. The key cancellation is expressed by counting proper colorings of a graph.

The coloring coefficient has a precedent in Derrida, Lebowitz and Speer, Appendix B, (B.1) and (B.2) \cite{arx07043742}. For a graph with an edge let \(c_n\) count proper colorings onto \(n\) specified colors. Differentiating \(\chi_G(x)=\sum_n\binom{x}{n}c_n\) at one gives \(\sum_{n\ge2}(-1)^n c_n/(n(n-1))\). Their entropy convention has the opposite sign. Here the vertices represent Gaussian cumulant tensors and the edges contract output indices. We use the cancellation to eliminate high orders with a uniform error bound.

Use \(t=2,\ldots,2k\) labeled vertices. Assign each vertex \(i\) a degree \(3\le j_i\le kh\) and place the tensor \(C_{j_i}\) there. Pair all the labeled slots, with no pair internal to a vertex. Write \(G\) for the resulting multigraph and \(T_G\) for the scalar obtained by summing the product of tensor entries over one common coordinate index per edge. Write \(\chi_G(x)\) for the polynomial counting proper colorings with \(x\) colors. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  D=\sum_{t=2}^{2k}\frac1{t!}
       \sum_{3\le j_1,\ldots,j_t\le kh}
       \frac1{\prod_i j_i!}\sum_{\rm pairings}
       \chi'_G(1)\,T_G
       +O_{m,k}(\kappa^{k+1/2}).$}\]

For \(t=2\) all edges run between the two vertices, \(\chi_G(x)=x(x-1)\), and the term is exactly \(W_{kh}/2\).

\textbf{Proof.} We first justify finite polynomial calculations. In what follows, use any fixed norm exponent \(p\ge2\), increasing it as needed depending only on \(k\). For sufficiently small fixed \(\theta\) and \(n\) a small fixed multiple of \(R\), hypercontractivity gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|G_j\|_p\le
 \left[C_{m,p}\,\kappa^{1/(4m)}j^{(m-1)/(2m)}\right]^j
 \quad(1\le j<n)$}\]

with bracket at most \(1/2\). Beyond any sufficiently large fixed \(J\) the sum is \(O_{m,k,p}(\kappa^{k+1/2})\) by extracting \(J+1\) powers of the bracket and summing the remaining geometric series. Here and below \(J\) can be increased depending on \(m,k,p\). Through any fixed degree, \(G_j\) for \(j>0\) has norm \(O_{m,j,p}(\sqrt\kappa)\) by the cumulant estimates. Thus \(\|P_n-1\|_p=O_{m,k,p}(\sqrt\kappa)\).

Apply the Taylor polynomial through degree \(2k\) in \(v\) of \(\Phi(1+v)\), with remainder at most \(C_k|v|^{2k+1}\) on the whole real line by growth outside a neighborhood of zero. Take \(p=2k+1\). By the entropy formula and Hölder\textquotesingle s inequality we may replace \(P_n\) in that polynomial by \(P_{J+1}\) at the stated error. Expand into cumulants and discard all terms with more than \(2k\) cumulant factors. Each individual pairing is bounded by the product of tensor norms, by joining arrays along all common slots. There are only boundedly many terms in the finite calculation.

To compute the coefficients, temporarily replace the Taylor polynomial by that of \((1+v)^x\) in \(v\), and differentiate its coefficients at \(x=1\) at the end. For positive integers \(x\), a product of \(x\) copies of \(P_{J+1}\) assigns a color to each cumulant vertex according to its copy. In one copy, the moment partition formula assigns the tensor product of its cumulants to the Hermite tensor of their total degree. For \(b\) ordered vertices in that copy the coefficient is \(1/(b!\prod j_i!)\), by counting partitions of the slots. Combining copies therefore gives \(1/(t!\prod j_i!)\) with all assignments of the \(t\) labeled vertices. Terms of Taylor degree greater than \(2k\) have more than \(2k\) vertices and cannot contribute. Integration of the Hermite tensors pairs slots only between distinct copies, by the same generating function argument as before. Thus colorings must be proper.

The truncation imposes a capacity of \(J\) slots per color. With or without this condition, the color count is polynomial in \(x\) by partitioning the vertices into nonempty color classes and assigning distinct colors to the classes by a falling factorial. Hence the preceding calculation for integers gives the required derivative. We can ignore the capacity at our precision. To see this take \(J\ge 2k((2k+2)m+1)\). If the total degree exceeds \(J\), some tensor already has norm \(O_{m,k,J}(\kappa^{k+1/2})\) by the spanning tree estimate. For all smaller totals the capacity is automatic.

Every component of \(G\) has an edge. If there are two or more components, \(\chi'_G(1)=0\) by multiplicativity. The derivative also vanishes if deleting some vertex disconnects the graph. Indeed splitting there into two subgraphs sharing only that vertex gives \(\chi_G(x)=\chi_{G_1}(x)\chi_{G_2}(x)/x\) by fixing its color. Both numerators vanish at one.

Finally, attach a weight \(w_j\) to each degree so that

\[\adjustbox{max width=\linewidth}{$\displaystyle  |C_j|=O_{m,j}(\kappa^{w_j/2}),\qquad
 w_j\in\{1,3/2,2,\ldots\},\qquad j\le h w_j+1 .$}\]

The matching proof gives this directly. For a star or triangle take weight one. For a maximum matching of size \(l\ge2\) take \(l+g/2\) since \(j\le lh+g\le h(l+g/2)\). Minimize over diagrams at the degree in question. A degree admitting no connected diagram has zero cumulant and may be omitted. In particular \(j>kh\) implies \(w_j\ge k+1/2\), since stars and triangles have at most \(h+1\) vertices.

Consider a vertex of degree \(j>kh\) in a surviving pairing. If there is only one other vertex it has the same degree. Otherwise the \(b\ge2\) other vertices stay connected upon deletion, using at least \(b-1\) internal edges. Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle  j\le\sum_{\rm others} j_i-2(b-1)
   \le h\sum_{\rm others} w_{j_i}+2-b .$}\]

Their combined weight also exceeds \(k\). The full pairing therefore costs \(O_{m,k,J}(\kappa^{k+1/2})\). This permits exactly the stated truncation and proves the formula.

\hypertarget{sec-sharpness-for-every-allowed-set}{}

\subsection{Sharpness for every allowed set}\label{sharpness-for-every-allowed-set}

If \(h=2\) use a single symmetric coordinate of order \(m\). Take the normalized sum of \(n\) independent products of \(m\) independent standard normals. Its third cumulant vanishes, but \(\kappa=(3^m-3)/n>0\) and \(D\sim\kappa^2/48\) by the theorem.

Now take \(h\ge3\). Put \(a=h-1\) and \(r=m-as\), so \(1\le r\le s\). Use \(n\) groups each of \(a\) independent standardized coordinates \(X_{ib}\) of order \(s\). Observe all these coordinates and also

\[\adjustbox{max width=\linewidth}{$\displaystyle        Y_i=\lambda Z\prod_{b=1}^{a} X_{ib}
                 +\sqrt{1-\lambda^2}\,V_i,\qquad
       \lambda=1/n,\quad N=n^6 .$}\]

Here \(Z\) is a single product of \(r\) independent standard normals shared by all groups. Each \(X_{ib}\) and \(V_i\) is a normalized sum of \(N\) independent products of respectively \(s\) and \(m\) independent standard normals. All blocks use separate fresh inputs. The observed vector has identity covariance and uses only orders \(s\) and \(m\) by disjointness of the inputs in each product.

Each pair \(X_{ib},Y_i\) contributes \(\lambda^2(2+O_m(1/N))\) to the covariance of their squares. Distinct \(Y\) coordinates contribute \((3^r-1)\lambda^4\) per pair. Each individual \(Y_i\) has fourth cumulant \(O_m(\lambda^4+1/N)\). Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle              \kappa=4a n\lambda^2+O_m(n^2\lambda^4+n/N)
                        \sim 4a/n .$}\]

For a cumulant of order at least three, independence separates the pure \(V\) terms and terms involving only \(X\) coordinates. Together their tensor norm is \(O_m(\sqrt n/N)\) through degree \(2h\) by symmetry and the cumulant rule for independent sums. In all remaining terms replace each \(Y_i\) by \(\lambda Z\prod_b X_{ib}\). With \(l\) such entries there is a factor \(\lambda^l\), and odd \(l\) vanishes by symmetry of \(Z\). Every listed \(X\) must belong to one of their groups by independence. For \(l\ge4\) there are \(O_m(n^l)\) possible nonzero entries and the norm costs \(O_m((\sqrt n\lambda)^l)\) by bounded moments. For \(l=2\) and equal groups it costs \(O_m(\sqrt n\lambda^2)\). With distinct groups every one of their \(2a\) variables must occur again, by symmetry in that variable. This requires degree at least \(2h\).

At degree \(2h\), for each unordered pair of distinct groups there are exactly \((2h)!\) permutations of their two \(Y\) coordinates and all their \(X\) coordinates. Each such cumulant equals \(\lambda^2\). Every proper partition has a vanishing block since the two copies of \(Z\) must meet and each \(X\) must meet its copy. Consequently

\[\adjustbox{max width=\linewidth}{$\displaystyle  W_{2h-1}=o(\kappa^2),\qquad
 W_{2h}\sim\binom n2\lambda^4,\qquad
 D\sim\frac{\kappa^2}{64a^2}.$}\]

For example orders one and three can hide the leading entropy from all tensors through degree five. Orders two and three always need at most degree four.

\hypertarget{sec-exact-moment-recovery-at-every-fixed-precision}{}

\subsection{Exact moment recovery at every fixed precision}\label{exact-moment-recovery-at-every-fixed-precision}

Here is a sharper question than detection. Given all mixed moments through total order \(L\), what is the least \(L\) allowing \textbf{any} estimator of \(D\) with uniform error \(o(\kappa^k)\)? The estimator knows the output dimension and orders. It receives no supplemental statistics.

\begin{statementframe}

\textbf{Theorem.} Allow every order in the integer interval \([s,m]\), with \(m\ge2\). Fix \(k\ge2\) integral. Except in the case below, the answer is \(L=kh\). When \(h\ge3\) and \(m=(h-1)s+1\) the answer is

\[\adjustbox{max width=\linewidth}{$\displaystyle  L=\max_{j=0,\ldots,k}
 \left\{h(k-j)+2j-
 \left\lceil\frac{(k-2-(2m-3)j)_+}{s}\right\rceil\right\}.       \quad\text{({R})}$}\]

\end{statementframe}

At this cutoff the error can be \(O_{m,k}(\kappa^{k+1/2})\). Below it there are two sequences in the same \textbf{fixed} dimension with identical moments through order \(L-1\) and entropy difference comparable to \(\kappa^k\). Even \(\kappa\) is identical. For example at orders one through three the least cutoff at cubic precision is eight, although the general \(kh\) bound gives nine.

The construction uses one hidden angle on each edge of a graph. Omitting even one output lets us change the hidden angles without any visible effect. A product using every output reveals the phase. The counting argument explains exactly how large this graph can be.

\hypertarget{sec-the-one-slot-exception}{}

\subsection{The one-slot exception}\label{the-one-slot-exception}

Only (R) needs an improved upper bound. In the matching proof, a center is a vertex adjacent to a leaf of the simple graph. Group it with its leaves. For a connected diagram with at least two disjoint edges, let \(c\) count centers, \(n\) count vertices that are neither centers nor leaves, and \(b\) be the number of leaves missing from the capacity \((h-1)c\). Thus the diagram has order \(v=hc+n-b\). Every center is paired with a leaf by the matching choice above. Consequently the weight \(l+g/2\) above equals \(w=c+n/2\). After deleting leaves, at most \(c+sb+mn\) slots remain, since a full center has just one slot left. Connectivity requires at least \(2(c+n-1)\) slots. Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle  c\le(m-2)n+sb+2,\qquad b\ge0.                              \quad\text{({S})}$}\]

A star or triangle has weight one. For counting only, assign it \(c=1,n=0,b=h-v\). This satisfies the first inequality of (S) since \(v\le h+1\) and \(v=h+1\) requires \(s=1\). Its \(b\) may be \(-1\).

The largest value of \(hc+n-b\) for nonnegative integers satisfying (S) and \(c+n/2\le k\) is (R). Indeed one may add vertices counted by \(n\) to exhaust any slack. Then \(n=2j\), \(c=k-j\) and the smallest permitted \(b\) gives the display. The maximum is at least \(2h\) by taking \(j=0\), since \(\lceil(k-2)/s\rceil\le k-2\).

It follows that a vertex of order \(v>L\) in the entropy expansion has weight at least \(k+1/2\), also in the star and triangle cases since neither is that large. If its deletion leaves \(p\ge2\) vertices forming a connected graph of orders \(v_i\), then \(v\le\sum v_i-2(p-1)\). Sum their counting triples and add \(2(p-1)\) to the total \(b\). The new \(b\) is nonnegative since \(2(p-1)\ge p\), and (S) holds because \(s\ge1\). The resulting count is at least \(v\), so the combined weight also exceeds \(k\). A single remaining vertex has the same order as the deleted vertex. This proves the sharper truncation by the same coloring cancellation.

\hypertarget{sec-graphs-attaining-the-count}{}

\subsection{Graphs attaining the count}\label{graphs-attaining-the-count}

Use loopless connected multigraphs. A leaf here means one \textbf{distinct} neighbor, irrespective of multiplicity. Each vertex has total degree in \([s,m]\). We want \(L\) vertices with \(c\) centers and \(n\) other nonleaves, \(2c+n=2k\). The nonleaves induce a connected graph on at least two vertices.

\begin{itemize}
\tightlist
\item
  For \(h=2\) take a cycle of length \(2k\) with edge multiplicities alternating between \(1\) and \(m-1\). There are no leaves.
\item
  For \(h\ge3\) and \(m\ge(h-1)s+2\) use a cycle of \(k\) centers (two parallel edges for \(k=2\)). Give each center \(h-1\) distinct leaves, each joined by \(s\) edges.
\item
  In (R) take a maximizing \(j\), and the associated \(c,n,b\) above. If \(n=0\) then \(c=k\). If \(n>0\) then \(c\ge2\), since \(c\le1\) gives at most \(2k+h-2\) while \(j=0\) gives at least \((h-1)k+2\). When \(b>0\), we have \(b\le c-2\). Give \(c-b\) centers one core slot each, give the \(n\) other nonleaves \(m\) each, and distribute \(c-2-(m-2)n\) extra slots among the remaining \(b\) centers on top of one each, between one and \(s\) extra per center. This is possible by the ceiling formula. These positive core degrees sum to \(2(c+n-1)\) and hence define a tree by the tree degree sequence criterion. Give each center \(h-1\) leaves except for those receiving extra slots, which get \(h-2\). Each leaf uses \(s\) edges.
\item
  If \(b=0,n=0\), join the two centers by one edge. For \(b=0,n>0\), place the \(n\) other nonleaves in a path with one center attached at each end. Distribute the remaining \(c-2\) centers evenly as pendant vertices along that path. The path vertices now have at least two distinct neighbors and degrees differing by at most one, all at most \(m\) by (S). Pair consecutive path vertices disjointly. Add parallel edges within each pair until the smaller degree is at least \(s\). The larger never exceeds \(m\) since \(s+1\le m\). In both cases give every center \(h-1\) leaves with multiplicity \(s\).
\end{itemize}

Here the core is the graph on the nonleaves alone. In particular a center of core degree one always has another neighbor among the leaves.

\hypertarget{sec-two-laws-agreeing-on-every-proper-marginal}{}

\subsection{Two laws agreeing on every proper marginal}\label{two-laws-agreeing-on-every-proper-marginal}

For each edge of the underlying simple graph take an independent circular complex variable of variance \(\mathbb E|Z|^2=1\), in chaos order equal to its multiplicity. Use a normalized sum of \(N\) independent products of that many independent standard circular complex normals, so its real and imaginary parts belong to that real chaos. Each product uses disjoint Gaussian inputs. Give one endpoint \(Z\) and the other \(\overline Z\). For a vertex \(i\) put

\[\adjustbox{max width=\linewidth}{$\displaystyle  P_i=\sqrt2\,\Re\left(e^{i\theta_i}\prod_{e\ni i} Z_{e,i}\right),$}\]

using its assigned factors. All angles are zero except at one nonleaf, whose angle is either zero or \(\pi/2\). At leaves observe \(P_i\) directly. At a nonleaf observe

\[\adjustbox{max width=\linewidth}{$\displaystyle  Y_i=t^{a_i}P_i+\sqrt{1-t^{2a_i}}\,V_i,\quad
 a_i=\begin{cases}2&\text{center},\\1&\text{otherwise}.\end{cases}$}\]

The independent noises \(V_i\) use fresh inputs and are standardized sums of \(N\) products of independent real normals of the corresponding vertex degree. The real parameter \(t\) tends to zero and \(N=\lceil t^{-20k}\rceil\). Each observed variable has the stated order, mean zero and variance one. Distinct coordinates are orthogonal because some edge meets just one of them.

Rotating the input to one edge transfers any phase between its endpoints while preserving the law of the inputs. We can therefore move the nonzero angle to any omitted vertex. The two models agree on \textbf{every proper marginal}. In particular the first possible difference occurs at total degree \(L\). With one copy of every coordinate the only surviving orientations are the two consistent choices on the connected graph, so this joint moment is

\[\adjustbox{max width=\linewidth}{$\displaystyle        2^{1-L/2}t^{2k}\cos\left(\sum_i\theta_i\right).$}\]

It is also the corresponding cumulant. A product using each member of a nonempty proper subset once has zero mean by the boundary edge. The radial fourth moments agree because \(L\ge4\) and the radial fourth moment uses at most two coordinates.

For any fixed finite list of moment calculations we can replace the edge variables and noises by their independent Gaussian limits with error \(O_{m,k}(N^{-1/2})\) for the orders needed here. Indeed the cumulants of order \(j\ge3\) of a normalized sum are \(O_{m,j}(N^{1-j/2})\). Use the finite moment partition formula. In this Gaussian comparison \(\kappa\asymp t^4\). Each incident leaf and center gives a positive covariance of squares of order \(t^4\), and other leaf pairs contribute zero. A pair of nonleaves contributes at most \(O(t^4)\), with nonnegative covariance by conditioning on their shared edge, and each nonleaf fourth excess is nonnegative and of order \(t^{4a_i}\) by conditioning on all but one incident factor. Without leaves, every vertex has at least two incident factors, so the fourth excess at a vertex is strictly positive at order \(t^4\). This proves the comparison also for the actual laws.

\hypertarget{sec-the-difference-survives-the-entropy-expansion}{}

\subsection{The difference survives the entropy expansion}\label{the-difference-survives-the-entropy-expansion}

Use the fixed polynomial expansion already proved on the actual models. Its finitely many cumulants may now be evaluated in the Gaussian comparison at cost \(O_{m,k}(t^{10k})\). We do not need entropy continuity under the replacement.

In a cumulant of order at least three, each nonleaf occurrence costs \(t^{a_i}\) exactly by multilinearity and independence of the Gaussian noises. Pure leaf cumulants vanish. A term changing between the two models has a cumulant containing every label, by the proper marginal identity. Every slot pairs with the same label outside this cumulant. Thus the term costs at least \(t^{4k}\). At that order each nonleaf occurs once in the distinguished cumulant and once among all other cumulants.

A nonzero cumulant containing some nonleaves once each and no other nonleaves must contain \textbf{all} nonleaves. Otherwise an edge of the connected core occurs just once. Moreover it must use each leaf exactly once. Indeed in the Gaussian comparison a product of one factor per nonleaf is linear in the real and imaginary components of each pendant edge separately. Taking its joint cumulant with Gaussian leaf observations extracts the corresponding Hermite coefficient. To see this directly, tilt by the exponential of a linear form in the leaves, normalized to mean one. The tilted cumulant of the nonleaves is their joint moment since every proper subproduct still has a boundary edge in the core. Gaussian translation makes this moment proportional to the product of the leaf tilt parameters, one per leaf. Differentiation at zero proves the assertion.

Consequently exactly two full cumulants contribute to the difference at order \(t^{4k}\). The \(L!\) permutations cancel the factorial in \(W_L\). We obtain

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_{0}-D_{\pi/2}=2^{1-L}t^{4k}+o(t^{4k}).$}\]

This proves necessity even for nonlinear estimators. The cutoff in (R) uses the full interval of available orders in the construction. For a sparse set the same upper bound holds, and the lower argument works whenever the displayed graph degrees are available.

\hypertarget{sec-proof-8}{}

\hypertarget{sec-an-additive-criterion-for-mixed-orders}{}

\section{An additive criterion for mixed orders}\label{an-additive-criterion-for-mixed-orders}

There is a simple arithmetic test for which cumulants matter above squared fourth-moment scale. For any finite nonempty set \(\mathcal P\) of positive orders, put \(m=\max\mathcal P\). Consider all vectors of identity covariance with each coordinate in one of these chaoses. There is no bound on dimension or multiplicities. Write \(C_j\) for the tensor of joint cumulants of order \(j\), given by the derivatives at zero of the \textbf{formal} log moment generating series. Set

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathcal R=\{j\ge4: p=q_1+\cdots+q_{j-1}
                \text{ for some }p,q_1,\ldots,q_{j-1}\in\mathcal P\}.$}\]

For \(j\ge4\) write \(B_j\) for \(C_j\) restricted to those entries whose actual orders have one equal to the sum of the others, with zeros elsewhere. Repetitions are allowed, and \(j\le m+1\) in this set.

\begin{statementframe}

\textbf{Theorem.} For sufficiently small \(\kappa\) depending only on \(m\), let \(D\) denote relative entropy to the standard Gaussian. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  c_m\left(\kappa^2/d^2+|C_3|^2+\sum_{j\in\mathcal R}|B_j|^2\right)
 \le D\le
 C_m\left(\kappa^2+|C_3|^2+\sum_{j\in\mathcal R}|B_j|^2\right).     \quad\text{({15})}$}\]

\end{statementframe}

A uniform bound by \(C_m\kappa^2\) alone holds exactly when every allowed order is odd and \(\mathcal R\) is empty. The bound \(D\le C_m(\kappa^2+|C_3|^2)\) holds uniformly over this class \textbf{if and only if} no allowed order is a sum of three or more allowed orders. For example every interval \([p,3p-1]\) of integer orders qualifies, whereas adding \(3p\) breaks the conclusion. For fixed dimension (15) determines the entropy rate up to constants.

\hypertarget{sec-only-a-star-can-contribute-above-this-scale}{}

\subsection{Only a star can contribute above this scale}\label{only-a-star-can-contribute-above-this-scale}

For \(m=1\) the vector is Gaussian and the assertions are immediate. For \(m\ge2\) apply the finite cumulant formula with \(k=1\). Among connected diagrams on at least four vertices, every diagram with two disjoint edges has norm at most \(C_m\kappa\). Every remaining diagram is a star, allowing parallel edges. Indeed all edges meet a given edge. If both its endpoints have further neighbors, those neighbors must coincide, and the resulting triangle cannot accommodate a fourth vertex. A closed star has one slot at the center for every slot of every leaf. Conversely if one order equals the sum of the others, every pairing must send every leaf slot to that center. The corresponding joint cumulant is the joint moment and equals the factorial of the center order times the inner product of its kernel with the symmetrized product of the leaf kernels.

Thus all terms of \(W_{m+1}\) outside the indicated order patterns, apart from third moments, cost \(O_m(\kappa^2)\) in squared norm. This gives the upper bound, and the lower follows from the Hermite tests through degree \(\max(4,m+1)\) and \(\kappa\le d|C_4|\).

\hypertarget{sec-necessity-and-the-role-of-each-term}{}

\subsection{Necessity and the role of each term}\label{necessity-and-the-role-of-each-term}

Suppose \(p=q_1+\cdots+q_s\) with \(s\ge3\). For each \(i\) take an independent \(X_i\) of order \(q_i\) formed as a normalized sum of \(N\) independent products of \(q_i\) independent standard normals. Use an independent \(W\) constructed the same way at order \(p\). Append the coordinate

\[\adjustbox{max width=\linewidth}{$\displaystyle                 Y=\lambda\prod_{i=1}^s X_i+\sqrt{1-\lambda^2}\,W .$}\]

Disjoint input sets put \(Y\) entirely in order \(p\). The vector has identity covariance. Independence and symmetry of the summands give zero joint third moments. In particular two other factors cannot pair every \(X_i\) in the product. The fourth moments of \(X_i,W\) are \(3+O_m(1/N)\) and \(\mathbb E X_i^2 Y^2-1=\lambda^2(\mathbb E X_i^4-1)\). Thus \(\kappa=4s\lambda^2+O_m(\lambda^4+1/N)\). But the conditional mean of \(Y\) forces \(D\ge\lambda^2/2\) and \(C_{s+1}(X_1,\ldots,X_s,Y)=\lambda\). This proves necessity by taking \(N\ge\lambda^{-4}\) and sending \(\lambda\) to zero.

In fact each distinct order \(s+1\ge4\) in the sum is necessary. In any fixed degree the formal log moment series of this example differs from its value at \(\lambda=0\) by

\[\adjustbox{max width=\linewidth}{$\displaystyle         \lambda\,t_Y\prod_i t_i+O_m(\lambda^2+1/N)$}\]

coefficientwise through degree \(m+1\). Differentiate at zero in \(\lambda\). The linear coefficient is \(t_Y\) times the product of the individual log derivatives for \(X_i\), each equal to \(t_i+O_m(1/N)\) to the needed degree since all cumulants above two of the symmetric normalized sums are \(O_m(1/N)\). The bounded Taylor remainder follows from their bounded moments through that degree. Thus deleting even the given order pattern up to permutations would leave an upper bound of order \(\lambda^4\) in the example.

Finally the third moment can be nonzero only on order triples \((p,q,r)\) with even sum satisfying the triangle inequalities, by the product formula. Every such pattern is necessary. Write \(p=a+b\), \(q=b+c\), \(r=c+a\) with nonnegative integer \(a,b,c\). Let \(U,V,W\) be independent products of respectively \(a,b,c\) independent standard normals, taking an empty product equal to one. At most one product is empty. The three coordinates \(UV,VW,WU\) have identity covariance, and their only nonzero third moments are permutations of the mixed triple with expectation one. Normalize a sum of \(N\) independent copies by \(\sqrt N\). The mixed third moment becomes \(1/\sqrt N\), while \(\kappa\) and all higher cumulants through the required order are \(O_m(1/N)\). The lower bound forces entropy at least \(c_m/N\). Every even allowed order admits its own repeated triangle, while three odd orders cannot have even sum. This proves the assertion about the pure quadratic rate.

\hypertarget{sec-proof-9}{}

\hypertarget{sec-correlated-observations-and-the-choice-of-divergence}{}

\section{Correlated observations and the choice of divergence}\label{correlated-observations-and-the-choice-of-divergence}

We return to the determinant estimate. The expansions above used a gradient in each row. When the same polynomial is measured along several directions there is a better choice. This part can be read directly after the determinant proof. We write \(D_*(Y)=\min\{1,D_{\rm KL}(\mathcal L(Y)\Vert\gamma)\}\) with a standard Gaussian reference in the output dimension. If an upper bound for \(D_*\) is below one, it bounds the full entropy of the original law. At every scale it bounds squared Hellinger distance \(1-\int\sqrt{d\mu\,d\gamma}\), by Jensen\textquotesingle s inequality applied to the square root of the density ratio.

Let \(f_1,\ldots,f_k\) be symmetric matrices with \(2\operatorname{tr} f_i f_j=\delta_{ij}\) and set \(F_i=I_2(f_i)\), meaning \(X^\top f_i X-\operatorname{tr} f_i\) at a standard Gaussian \(X\). Write \(\kappa=\mathbb E|F|^4-k(k+2)\). Let \(h_1,\ldots,h_s\) be orthonormal symmetric matrices in Hilbert-Schmidt norm. On a fresh standard Gaussian in the product space put

\[\adjustbox{max width=\linewidth}{$\displaystyle             Y_{ia}=I_2(f_i\otimes h_a).$}\]

\begin{statementframe}

\textbf{Theorem.} For an absolute constant \(C\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_*(Y)\le C s^{3/2}\kappa.        \quad\text{({1})}$}\]

\end{statementframe}

In particular \(H^2(\mathcal L(Y),\gamma_{ks})\le C' s^{3/2}\kappa\). The exponent is sharp by Rácz and Richey, Theorem 1.2 \cite{arx161105838}. Every list of quadratic observations on jointly Gaussian standard inputs with cross-covariances \(\langle u_i,u_j\rangle I\) for unit vectors \(u_i\) is included by taking the span of \(u_j u_j^\top\) and applying a deterministic linear map. Neither the number of listed vectors nor their smallest nonzero covariance eigenvalue appears.

The key is a freedom in integration by parts. If a quadratic mixes a common variable with a fresh one, integrating against the fresh variable avoids charging the common variable for every observation. For a general subspace there is no given distinction between common and fresh. We construct one by splitting an operator into high and low eigenspaces. What remains in the high eigenspace is controlled just by its dimension.

\hypertarget{sec-the-small-error-criterion}{}

\subsection{The small-error criterion}\label{the-small-error-criterion}

We use the following consequence also for polynomials of higher degree. Let \(B=DY\) and let the rows of \(U\) have degree at most \(m-1\), with rowwise Gaussian divergence \(\delta U=Y\), \(\mathbb E UU^\top\preceq C_m I\). Set

\[\adjustbox{max width=\linewidth}{$\displaystyle  S=U B^\top,\qquad e^2=\mathbb E|S-I|^2+
             \mathbb E|UU^\top-\mathbb E UU^\top|^2 .$}\]

For \(e\le1/2\) the entropy of the original law relative to standard Gaussian is at most \(C_m e^2\) by the direct entropy theorem, since \(\|U\|_{\rm op}^2\le C_m+|UU^\top-\mathbb E UU^\top|\). For \(e>1/2\) use \(D_*(Y)\le1\le4e^2\). Conversely, the capped estimate also guarantees a probability \(\nu\) with \(d_{\rm TV}(\mathcal L(Y),\nu)+D_{\rm KL}(\nu\Vert\gamma)\le D_*(Y)\). Take the original law below the cap and the Gaussian otherwise.

\hypertarget{sec-choosing-the-divergence}{}

\subsection{Choosing the divergence}\label{choosing-the-divergence}

Let \(R=\sum_a h_a^2\) and denote by \(H\) its spectral projection for eigenvalues larger than \(\sqrt s\). Put \(L=I-H\). Since \(\operatorname{tr}R=s\), the rank of \(H\) is at most \(\sqrt s\). Replace \(h_a\) by

\[\adjustbox{max width=\linewidth}{$\displaystyle      b_a=H h_a H+L h_a L+2L h_a H,\qquad
     R_b=\sum_a b_a b_a^\top .$}\]

Symmetrization recovers \(h_a\). Moreover the linear replacement on symmetric matrices has squared norm at most two, by summing squared norms of the four blocks. We have

\[\adjustbox{max width=\linewidth}{$\displaystyle  \operatorname{tr} R_b\le2s,\qquad \|R_b\|_{\rm op}\le 10\sqrt s.$}\]

For a vector \(x\), Bessel gives \(\sum_a |H h_a H x|^2\le\operatorname{rank}(H)|Hx|^2\), testing against the matrices \(u(Hx)^\top\) for an orthonormal basis \(u\) of the range of \(H\). Also

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_a|(L h_a L+2H h_a L)x|^2
 \le4\sum_a|h_a Lx|^2\le4\sqrt s\,|Lx|^2 .$}\]

Combining these bounds for \(b_a^\top x\) proves the assertion.

On the product-space input \(X\), choose the row \(U_{ia}=(f_i\otimes b_a)X\), written as a vector. Its divergence is \(Y_{ia}\) since the symmetric part is \(f_i\otimes h_a\). The row Gram expectation is \(\tfrac12 I_k\otimes(\langle b_a,b_b\rangle)_{ab}\preceq I\). This is where the divergence slot must be the \textbf{row} of \(b_a\).

Write \(T_f=\sum_i f_i^2\). For deterministic matrices \(A,C\) we have \(\operatorname{Var}((AX)\cdot(CX))\le2\|A^\top C\|_{\rm HS}^2\). Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 \mathbb E|S-I|^2
 &\le8\operatorname{tr}(T_f^2)\operatorname{tr}(R_b R),\\
 \mathbb E|UU^\top-\mathbb E UU^\top|^2
 &\le2\operatorname{tr}(T_f^2)\operatorname{tr}(R_b^2).
 \end{aligned}$}\]

Indeed \(B_{jb}=2(f_j\otimes h_b)X\) and \(\sum_{a,b}\|b_a^\top h_b\|^2=\operatorname{tr}(R_b R)\), with the other identities identical. Both trace products involving the observation space are \(O(s^{3/2})\). Finally \(\operatorname{tr} T_f^2=\sum_{i,j}\|f_i f_j\|^2\le\kappa/16\) by the top-chaos product formula. In that formula four of the six choices of two slots exchange one pair and each contributes \(2!^2\|f_i f_j\|^2\). This proves (1). Countably many inputs follow by truncation, restoration of orthonormal bases, and lower semicontinuity of capped entropy.

\hypertarget{sec-sharpness-and-checks}{}

\subsection{Sharpness and checks}\label{sharpness-and-checks}

\begin{itemize}
\tightlist
\item
  Take \(k=1\) and the standardized centered sum of \(N\) normal squares, so \(\kappa=12/N\). Take all symmetric matrices on \(\mathbb R^p\), of dimension \(s=p(p+1)/2\). At \(N=p^3\) the vector is an invertible linear image of a centered rescaled Wishart matrix. Its Gaussian comparison is the matching GOE. The positive limiting total variation in Rácz and Richey \cite{arx161105838} excludes \(s^\beta\kappa\) for \(\beta<3/2\) even for squared Hellinger. This full space is spanned by rank-one directions by polarization.
\item
  On the space spanned by normalized symmetric pairs between \(e_1\) and \(e_2,\ldots,e_{s+1}\), the old trace \(\operatorname{tr} R^2\) is of order \(s^2\). The replacement puts every divergence slot on a distinct leaf, and \(\|R_b\|_{\rm op}=2\) for \(s>4\). The proof then gives \(O(s\kappa)\).
\item
  Retain the earlier estimate whenever \(\operatorname{tr}R^2\) is smaller by simply taking \(b_a=h_a\). This proof is for the original law in Hellinger distance. The entropy estimate for the original law requires a small error. No growing-order expansion follows just by substituting nonsymmetric rows into a gradient proof.
\end{itemize}

\hypertarget{sec-proof-10}{}

\hypertarget{sec-simultaneous-control-of-matrix-norms}{}

\section{Simultaneous control of matrix norms}\label{simultaneous-control-of-matrix-norms}

A tensor can be viewed as a matrix in many ways. We want to write it as a sum of \(m\) pieces, each with a designated slot. A piece must have small operator norm whenever its designated slot lies on the row side. One extra index, which lists the observations, always lies on the column side. If all observations have a common first factor, prescribing that slot in advance can cost the entire number of observations in squared norm.

Let \(T:A\to H_1\otimes\cdots\otimes H_m\) be a contraction between real Hilbert spaces, \(s=\dim A\ge1\), \(m\ge2\). Regard \(T\) as a tensor with the extra index \(A\). For \(\varnothing\ne J\subseteq [m]\) let \(X_J\) have rows indexed by the factors in \(J\) and columns indexed by everything else, including \(A\). Write \(\|X\|_J=\|X_J\|_{\rm op}\) and \(|X|\) for Hilbert-Schmidt norm.

\begin{statementframe}

\textbf{Theorem.} There is a decomposition

\[\adjustbox{max width=\linewidth}{$\displaystyle  T=\sum_{i=1}^m Z_i,\qquad
 \sum_i Z_i^*Z_i\preceq C_m I_A,\qquad
 \|Z_i\|_J^2\le C_m s^{1-1/m}\quad(i\in J).                 \quad\text{({2})}$}\]

\end{statementframe}

Here \(C_m\) can change at each occurrence and depends only on \(m\). The exponent cannot be decreased, even for symmetric tensors.

There are two difficulties. A bound on one slot need not control the same slot together with others. Also, controlling the average size of the images of an orthonormal basis need not control the worst linear combination. We handle the first by projecting onto all the matrix balls at once and the second by varying the weights on that basis.

\hypertarget{sec-project-once}{}

\subsection{Project once}\label{project-once}

Work first in finite dimensions. We first prove (2) with the operator inequality replaced by \(\sum_i |Z_i|^2\le C_m s\). Fix \(L=2^{m+2}\) and put

\[\adjustbox{max width=\linewidth}{$\displaystyle        t_j=L^{j(m-j)}s^{1-j/m},\qquad 1\le j\le m .$}\]

Let \(X\) be the closest tensor to \(T\) in Hilbert-Schmidt distance with \(\|X\|_J^2\le t_{|J|}\) for every nonempty proper \(J\). There are positive semidefinite matrices \(A_J\) on the factors of \(J\) such that, extending each by the identity on other factors,

\[\adjustbox{max width=\linewidth}{$\displaystyle  T=X+\sum_J A_J X,\qquad X_J X_J^* A_J=t_j A_J,\qquad j=|J|.     \quad\text{({3})}$}\]

Indeed the constraints have a strict interior point at zero, so the normal cone of the intersection is the sum of the normal cones. At a boundary point of a matrix operator ball of radius \(r\), a normal \(N\) satisfies \(\langle N,X_J\rangle=r\|N\|_*\), with nuclear norm on the right. Each nonzero term \(\sigma u v^*\) in a singular value decomposition of \(N\) must have \(X_J v=r u\) and \(X_J^*u=r v\). It therefore equals \((\sigma/r)uu^*X_J\). Interior constraints contribute zero. This proves (3).

Since every \(A_J\) acts on the output, \(X=(I+\sum_J A_J)^{-1}T\) has \(\|X\|_{[m]}\le1=\sqrt{t_m}\). Write \(a_J^2=|A_J X|^2=t_j\operatorname{tr}(A_J^2)\), taking this trace on \(J\) alone. We need

\[\adjustbox{max width=\linewidth}{$\displaystyle                       \sum_J a_J^2\le2s .                     \quad\text{({4})}$}\]

Positivity alone would not justify dropping cross terms of noncommuting matrices.

\hypertarget{sec-why-overlapping-sets-do-not-cancel-the-gain}{}

\subsection{Why overlapping sets do not cancel the gain}\label{why-overlapping-sets-do-not-cancel-the-gain}

For disjoint \(J,K\) the matrices commute and \(\langle A_J X,A_K X\rangle\ge0\). For \(J\subseteq K\), (3) makes this inner product \(t_k\operatorname{tr}(A_J A_K)\ge0\), with \(k=|K|\) and the trace on \(K\).

For crossing sets write \(B=J\cap K\), \(C=J\setminus K\), \(D=K\setminus J\), and \(E\) for the remaining indices including \(A\). Use the same letters for the corresponding tensor spaces. Choose orthonormal eigenvectors \(u_n\) of \(A_J\) for its positive eigenvalues, with projectors \(P_n\). Write \(P_n X=u_n\otimes v_n\). Regard \(u_n,v_n\) as matrices \(U_n:B\to C\) and \(V_n:D\to E\). For arbitrary signs,

\[\adjustbox{max width=\linewidth}{$\displaystyle  \left\|\sum_n\pm P_n X\right\|_K^2
 \le \left\|\sum_n U_n^*U_n\right\|_{\rm op}
      \left\|\sum_n V_n V_n^*\right\|_{\rm op}
 \le \frac{t_{|B|}}{t_j}t_{|J\cup K|}
 \le \frac{t_k}{L^2}.                                        \quad\text{({5})}$}\]

In subscripts on \(t\), the set sizes count slots. For the first inequality transpose the flattening and factor \(\sum_n\pm U_n\otimes V_n\) through the column of \(U_n\otimes I_D\) followed by the row of \(\pm I_C\otimes V_n\). For the second, take the partial trace over \(C\) of \(\sum_n P_n\preceq X_J X_J^*/t_j\). For the other factor, contracting \(X\) against a unit vector on \(E\) and then projecting its \(J\) indices onto the \(u_n\) costs at most \(\|X\|_{J\cup K}\). Finally the ratio \(t_{|B|} t_{|J\cup K|}/(t_j t_k)\) equals \(L^{-2|C||D|}\). This is why the thresholds have a curved exponent of \(L\).

Let \(Q_l\) be the corresponding eigenprojectors for \(K\). The tensor \(Q_l X\) has matrix rank one across \(K\) and norm \(\sqrt{t_k}\). Choosing signs in (5) gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_n|\langle P_n X,Q_l X\rangle|\le t_k/L,\qquad
 \sum_l|\langle P_n X,Q_l X\rangle|\le t_j/L .$}\]

Multiply by the eigenvalues \(\lambda_n,\mu_l\) using \(2\lambda_n\mu_l\le\lambda_n^2+\mu_l^2\). Thus \(2|\langle A_J X,A_K X\rangle|\le (a_J^2+a_K^2)/L\) for crossing sets. Expanding (3) in squared norm, the terms with \(X\) have nonnegative sign and each set meets fewer than \(2^m\) others. Hence \(s\ge |T|^2\ge(1-2^m/L)\sum_J a_J^2\), proving (4).

\hypertarget{sec-assign-each-correction-outside-its-set}{}

\subsection{Assign each correction outside its set}\label{assign-each-correction-outside-its-set}

Give \(X\) to any slot. Give \(A_J X\) to any one slot \(i\) outside \(J\). For \(K\) containing \(i\), the first inequality of (5) still holds with \(\lambda_n U_n\) in place of \(U_n\), including when \(B\) is empty, interpreted as a scalar factor. Since \(|U_n|=1\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|A_J X\|_K^2
 \le \Big(\sum_n\lambda_n^2\Big)t_{|J\cup K|}
 \le 2s\,t_{|J\cup K|}/t_j
 \le C_m s^{1-1/m}.$}\]

The union gained at least one slot. Adding the finitely many pieces at each slot and using (4) proves the asserted average bound and all the matrix bounds.

\hypertarget{sec-upgrade-from-the-average-to-every-direction}{}

\subsection{Upgrade from the average to every direction}\label{upgrade-from-the-average-to-every-direction}

For any positive semidefinite \(W\) on \(A\) of trace one, group its eigenvectors by eigenvalue below \(1/s\) and in the intervals \([2^q/s,2^{q+1}/s)\) for \(q\ge0\). Apply the average result separately to \(T\) on each nonempty group, then put the columns back together. A group of size \(d\) contributes at most \(C_m d\) to \(\sum_i |Z_i|^2\). Multiplying by its largest weight and summing gives

\[\adjustbox{max width=\linewidth}{$\displaystyle               \sum_i\operatorname{tr}(W Z_i^*Z_i)\le 3C_m .$}\]

Indeed the small group costs at most \(C_m\), and in all other groups the largest weight is at most twice the average. Across any fixed \(J\) these groups occupy disjoint columns. The squared operator norms therefore add as an upper bound. Their sum for \(i\in J\) is bounded by

\[\adjustbox{max width=\linewidth}{$\displaystyle  C_m\left(s^{1-1/m}+\sum_{q\ge0}(s\,2^{-q})^{1-1/m}\right).$}\]

Impose just these enlarged matrix bounds and \(\sum_i Z_i=T\). This is a compact convex set in finite dimensions, since it includes the full cut for each piece. The weighted cost is convex in the pieces and linear in \(W\). The finite-dimensional minimax theorem now gives a single decomposition with the same cost bound for every \(W\). Testing rank-one \(W\) proves (2). For infinite factor spaces, project to increasing finite-dimensional subspaces containing approximations to the finitely many columns. The uniform Hilbert-Schmidt bounds give weakly convergent subsequences. Testing against fixed vectors in each flattening passes the bounds to the limit.

\hypertarget{sec-symmetric-observations-and-optimality}{}

\subsection{Symmetric observations and optimality}\label{symmetric-observations-and-optimality}

If \(T e_a=h_a\) are symmetric tensors on the same space, permute slot \(i\) of \(Z_i\) to the first position, average over permutations of the remaining slots and sum over \(i\). Call the resulting columns \(b_a\). Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  \operatorname{Sym} b_a=h_a,\qquad
 \|b\|_{[m]}^2\le C_m,\qquad
 \|b\|_J^2\le C_m s^{1-1/m}\quad(1\in J).                     \quad\text{({6})}$}\]

Indeed each permuted cut in question originally contained the assigned slot. Conversely let the \(h_a\) be an orthonormal basis of all symmetric tensors on \(\mathbb R^p\), so \(s=\binom{p+m-1}{m}\). Any such choice with \(\operatorname{Sym} b_a=h_a\) has \(\sum_a|b_a|^2\ge s\). Its first flattening has only \(p\) rows and thus squared operator norm at least \(s/p\ge c_m s^{1-1/m}\). Even allowing a different choice of the columns cannot improve this power.

\hypertarget{sec-proof-11}{}

\hypertarget{sec-a-dimension-saving-at-every-fixed-order}{}

\section{A dimension saving at every fixed order}\label{a-dimension-saving-at-every-fixed-order}

Suppose a Gaussian polynomial is nearly normal by a fourth moment test. How many correlated copies can one inspect jointly? Listing the same input twice cannot matter. Even the dimension of the span of the inputs can mislead, since a quadratic on a line and the full matrix of quadratic coefficients carry different amounts of information. The natural dimension counts independent directions in the \emph{tensor} of observations.

For a standard Gaussian input \(X\) on a real Hilbert space, define \(I_q(v^{\otimes q})\) by

\[\adjustbox{max width=\linewidth}{$\displaystyle  \exp(tX(v)-t^2|v|^2/2)=\sum_{q\ge0} I_q(v^{\otimes q})\,t^q/q! .$}\]

Extend by linearity and continuity on symmetric tensors. The Gaussian exponential identity gives \(\mathbb E I_p(f)I_q(g)=\mathbf1_{p=q}\,p!\langle f,g\rangle\), understood as zero for distinct orders.

Let \(F_i=I_{m_i}(f_i)\) have joint covariance \(I_k\), where \(1\le m_i\le m\). For each \(i\) take any orthonormal list \(h_{ia}\) of \(s_i\ge1\) symmetric tensors of order \(m_i\) on a common auxiliary space. On a standard Gaussian on the product of the original and auxiliary spaces form

\[\adjustbox{max width=\linewidth}{$\displaystyle  Y_{ia}=I_{m_i}(f_i\otimes h_{ia}),\qquad
 d=\sum_i s_i,\qquad q_{ij}=\mathbb E F_i^2 F_j^2-1-2\mathbf1_{i=j}.$}\]

The tensor product pairs corresponding slots. Thus \(Y\) has covariance \(I_d\). For observations of \(F_i\) along unit directions \(u\) in the auxiliary space, use a basis of the span of the powers \(u^{\otimes m_i}\) and apply a linear map. The inputs along \(u,v\) have correlation \(\langle u,v\rangle\). The probability distances below can only decrease when the same map is applied to both laws.

\begin{statementframe}

\textbf{Theorem.} Each \(q_{ij}\) is nonnegative. With the capped entropy defined in the quadratic case,

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_*(Y)
 \le C_m\sum_{i,j} q_{ij}\,s_j s_i^{1-1/m_i}
 \le C_m s^{2-1/m}\kappa,                                   \quad\text{({7})}$}\]

where \(s=\max_i s_i\) and \(\kappa=\mathbb E|F|^4-k(k+2)\). Consequently the same bounds up to a constant apply to \(H^2(\mathcal L(Y),\gamma_d)\) since \(H^2\le D_*\). The constants are independent of \(k\), the input dimensions and the conditioning of the list. They depend on the maximal order. When the upper bound is below one it controls relative entropy.

\end{statementframe}

For example, the interactions of a linear coordinate with a degree \(m\) coordinate cost at most \(C_m s\) per unit of \(q_{ij}\) when both lists have size \(s\). Indeed only a single slot can be contracted, and we may use the full matrix bound on the linear list in either direction. We prove this refinement below.

\hypertarget{sec-why-the-fourth-moment-suffices}{}

\subsection{Why the fourth moment suffices}\label{why-the-fourth-moment-suffices}

Multiplying the generating functions and expanding their extra factor \(\exp(tu\langle v,w\rangle)\) gives the product formula by polarization. For orders \(p,n\) the term contracting \(r\) pairs of slots has coefficient \(r!\binom pr\binom nr\) and kernel \(\operatorname{Sym}(f_i\otimes_r f_j)\) of order \(p+n-2r\).

In particular the squared norm in probability of the top component of \(F_i F_j\) is the sum over permutations of the inner products of \(f_i\otimes f_j\) with its permuted tensor. Each permutation exchanging \(r\) slots contributes \(|f_i\otimes_r f_j|^2\), by grouping the unexchanged slots. The terms exchanging none sum to one. When \(p=n\), the terms exchanging all sum to \(\mathbf1_{i=j}\) and the constant component contributes another \(\mathbf1_{i=j}\). The remaining components have nonnegative squared norms. Thus

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_{\substack{1\le r\le\min(p,n)\\2r<p+n}}
                  |f_i\otimes_r f_j|^2\le q_{ij}.$}\]

In particular this includes \(r=\min(p,n)\) for unequal orders.

\hypertarget{sec-where-to-differentiate}{}

\subsection{Where to differentiate}\label{where-to-differentiate}

For each list choose \(b_{ia}\) as in (6), with the first slot distinguished and the rest symmetric. In order one use \(b_{ia}=h_{ia}\). Write \(U_{ia}\) for the vector obtained by leaving the first paired slot of \(f_i\otimes b_{ia}\) free and integrating the others by \(I_{m_i-1}\). Gaussian divergence symmetrizes the kernel and raises the order by one, so \(\delta U_{ia}=Y_{ia}\). This follows by testing against the generating function and differentiating it. The row of \(B=DY\) is the same construction with \(m_i h_{ia}\) in place of \(b_{ia}\). By orthogonality,

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathbb E UB^\top=I_d,\qquad
 \mathbb E UU^\top=\bigoplus_i m_i^{-1}
       (\langle b_{ia},b_{ic}\rangle)_{a,c}\preceq C_m I_d .$}\]

For a list \(z_i\) write \(M_{z_i,r}\) for the product of its first \(r\) slot matrix with its transpose, summing over the list index and unused slots. For either \(z_j=b_j\) or \(h_j\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_{a,c}|b_{ia}\otimes_r z_{jc}|^2
 =\operatorname{tr}(M_{b_i,r}M_{z_j,r})
 \le C_m s_i^{1-1/m_i}s_j .$}\]

Here (6) bounds the operator norm of the first matrix and the trace of the second. In order one the matrix is a projection, so if either order is one this trace product is at most \(C_m s\) by taking the projection in operator norm.

In the scalar product of rows of \(U\) with rows of \(B\) or \(U\), the free slot is already contracted. The product formula contracts \(r-1\) further slots. After centering, precisely the indices with \(2r<p+n\) can remain. Before symmetrization each kernel has norm equal to the product of the original and auxiliary contraction norms. Symmetrizing cannot increase this norm. The isometry and the two preceding bounds yield

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathbb E|UB^\top-I_d|^2+
 \mathbb E|UU^\top-\mathbb E UU^\top|^2
 \le C_m\sum_{i,j} q_{ij}\,s_i^{1-1/m_i}s_j .$}\]

The small-error criterion proves (7). For countably many inputs approximate by finite-dimensional projections and restore orthonormality within each order and list by the inverse square root of the projected Gram matrix. The fourth moments converge by hypercontractivity. Lower semicontinuity of capped entropy gives the result.

\hypertarget{sec-how-far-can-the-power-fall}{}

\subsection{How far can the power fall?}\label{how-far-can-the-power-fall}

For a fixed \(m\ge2\) take the full symmetric tensor space on \(\mathbb R^p\), so \(s=\binom{p+m-1}{m}\). In this case \(M_{h,1}=(s/p)I_p\) by orthogonal invariance and trace. Thus every choice with \(\operatorname{Sym} b_a=h_a\) pays

\[\adjustbox{max width=\linewidth}{$\displaystyle                  \operatorname{tr}(M_{b,1} M_{h,1})\ge s^2/p .$}\]

This rules out a better power in the separate first-contraction estimate. It leaves open cancellations in the law.

There is also an obstruction in the law itself. Consider a single polynomial, writing \(H_m\) for the probabilists\textquotesingle{} Hermite polynomial,

\[\adjustbox{max width=\linewidth}{$\displaystyle  F=\lambda\frac{H_m(X_0)}{\sqrt{m!}}+
 \sqrt{\frac{1-\lambda^2}{N}}\sum_{j=1}^N\frac{H_m(X_j)}{\sqrt{m!}},
 \qquad N=p^{2m},\qquad \lambda=A_m p^{-(m-1)/2}.$}\]

The inputs are independent standard normals and \(p\) is large. Independence gives \(\kappa=c_m(\lambda^4+(1-\lambda^2)^2/N)\) with \(c_m>0\) the fourth cumulant of a normalized Hermite polynomial. Thus \(\kappa\) has order \(s^{-2+2/m}\).

Test the maximum of \(\langle Y,u^{\otimes m}\rangle\) in the chosen basis over a fixed Euclidean \(1/2\)-net of the unit sphere of cardinality at most \(5^p\), obtained by packing. Under the reference law every test is standard normal, so the maximum is below \(3\sqrt p\) with probability tending to one. Under the other law, the inputs become independent standard Gaussian vectors \(G_j\) in \(\mathbb R^p\) and each test evaluates \(F\) on \(\langle G_j,u\rangle\). Choose a net point nearest to \(G_0/|G_0|\). With high probability \(\langle G_0,u\rangle\ge(7/8)|G_0|\ge\sqrt p/2\). Since \(H_m\) is monic, choosing the fixed \(A_m\) sufficiently large makes the first summand at least \(5\sqrt p\) there. Conditionally on \(G_0\) the other terms have mean zero and total variance at most one. The maximum therefore exceeds \(3\sqrt p\) with probability tending to one.

Consequently total variation tends to one. This is a pure-chaos version of the search for a planted direction in De and Kunisky\textquotesingle s diluted tensor models \cite{arx261115803}. It excludes every power below \(2-2/m\) in (7), even if the constant can depend arbitrarily on \(m\). For \(m\ge5\) this excludes the sharp quadratic power \(3/2\). No fixed power below two works at every order. The best exponent for each order above two remains open.

\hypertarget{sec-proof-12}{}

\hypertarget{sec-counting-directions-after-mixing-the-outputs}{}

\section{Counting directions after mixing the outputs}\label{counting-directions-after-mixing-the-outputs}

A measurement can mix different polynomials, different directions and even different orders. Expanding it into a list for each polynomial can be wasteful. For instance a single sum of \(k\) polynomials along \(k\) different directions still gives one number. We give a bound that needs no such expansion in the dimension cost.

Keep the assumptions on \(F\) in (7). For each \(p\) let \(K_p\) index the coordinates of order \(p\) and let \(E\) be the auxiliary Hilbert space. Take \(d\) measurements

\[\adjustbox{max width=\linewidth}{$\displaystyle  Y_a=\sum_p\sum_{i\in K_p} I_p(f_i\otimes h_{ia}),
 \qquad h_{ia}\in\operatorname{Sym}^p E,\qquad
 \sum_{p,i}\langle h_{ia},h_{ic}\rangle=\mathbf1_{a=c}.$}\]

Thus the measurements have identity covariance. Any finite set of linear measurements can be reduced to this case by taking an orthonormal basis of its span. For each order define

\[\adjustbox{max width=\linewidth}{$\displaystyle  R_p=\sum_{i\in K_p,a}h_{ia} h_{ia}^*,\qquad
 r_p=\operatorname{tr}\min(R_p,I),\qquad
 w_p(r)=\min\{r,r^{1-1/p}\}\quad (r>0),\quad w_p(0)=0 .$}\]

The outer product is on the space of whole symmetric tensors. An eigenvalue \(\lambda\) contributes its mass up to one, however often the direction is reused. In particular \(r_p\le\operatorname{rank}R_p\) and \(\sum_p r_p\le d\).

\begin{statementframe}

\textbf{Theorem.} The capped entropy satisfies

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 &D_*(Y)\\
 &\qquad\le C_m\sum_{p,n}w_p(r_p)\,r_n
              \sum_{i\in K_p,j\in K_n} q_{ij}
 \le C_m d^{2-1/m}\kappa.                                    \quad\text{({8})}
 \end{aligned}$}\]

\end{statementframe}

For a bound below one this estimates the full relative entropy. This includes arbitrary projections of the complete array of polynomial coefficients. For a full list of \(s\) common orthonormal directions per coordinate at a single order, \(R_p\) is \(k\) times a rank \(s\) projection. Thus (8) recovers the cost \(s^{2-1/p}\) even though \(d=ks\). For an example between the extremes take \(k=d\ge2\) and measure polynomial \(i\) only along the tensor \(\sqrt{1-1/d}\,v+\sqrt{1/d}\,v_i\), where \(v,v_1,\ldots,v_d\) are orthonormal. The span has dimension \(d\) but \(r_p=1+(d-1)/d\). The separate-list estimate also handles this example. For a single sum with \(k\) orthogonal directions weighted by \(1/\sqrt k\), the span still has dimension \(k\) and \(r_p=1\).

\hypertarget{sec-one-slot-for-every-linear-combination}{}

\subsection{One slot for every linear combination}\label{one-slot-for-every-linear-combination}

Fix an order \(p\) and abbreviate \(r=r_p\). Write \(A=\mathbb R^d\) and \(K=\mathbb R^{K_p}\). The same array has two useful matrix forms. As a map \(A\to K\otimes E^{\otimes p}\) it is a contraction by the hypothesis on the measurements. As a map \(A\otimes K\to E^{\otimes p}\) its product with its transpose is \(R_p\). For a unit \(x\in K\) write \(h(x)_a=\sum_i x_i h_{ia}\).

We claim that there are \(b_{ia}\), symmetric in the last \(p-1\) slots with \(\operatorname{Sym} b_{ia}=h_{ia}\), such that

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 \|b:A\to K\otimes E^{\otimes p}\|_{\rm op}&\le C_m,\\
 \sup_{|x|=1}|z(x)|^2&\le C_m r \qquad(z=h,b),\\
 \sup_{|x|=1}\|b(x)\|_J^2&\le C_m w_p(r)\qquad(1\in J).
 \end{aligned}                                               \quad\text{({9})}$}\]

The middle norm sums over all measurement columns. The zero case is immediate. For \(0<r<1\) take \(b=h\) since the total squared norm is then \(r\). Assume henceforth \(r\ge1\).

For \(p=1\) use \(b=h\) on both parts below. Indeed \(h(x)h(x)^*\preceq R_1\) and \(h(x)\) is a contraction. Testing in an eigenbasis of \(R_1\) gives \(|h(x)|^2\le r_1\). In this case the high and low parts retain their original coefficients and all subsequent estimates use the two operator bounds directly. Assume \(p\ge2\) for the decomposition.

Project in \(\operatorname{Sym}^p E\) onto eigenvalues of \(R_p\) larger than one. The high part has range dimension at most \(r\). Apply (6) to an orthonormal basis of this range and extend the resulting assignment linearly on the range. Its operator norm is bounded, so applying it to every \(h_{ia}\) in this part preserves the first bound in (9). For each unit \(x\), the projected map \(h(x):A\to\operatorname{Sym}^p E\) is a contraction into that range. Composing the basis assignment with this contraction on the column side preserves all cut bounds. Its squared Hilbert-Schmidt norm is at most \(C_m\) times the range dimension. This proves (9) for this part.

On the low part call the array \(T\). We have simultaneously

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|T:A\to K\otimes E^{\otimes p}\|_{\rm op}\le1,\qquad
 \|T:A\otimes K\to E^{\otimes p}\|_{\rm op}\le1,\qquad |T|^2\le r .$}\]

Apply the average version of (2) with both \(A,K\) on the column side. The proof through (5) only used a bound on total squared norm and a bound of one on the full cut. It therefore works with any real budget \(s\ge\max(1,|T|^2)\) regardless of column count. Moreover (4) gives \(\sum_J a_J^2\le 2|T|^2\), so the sum of squared norms of the pieces is at most \(C_m|T|^2\).

For \(r\ge1\) repeat the minimax step on \(A\) alone. For a trace-one weight use a small group below \(1/r\) and groups in \([2^q/r,2^{q+1}/r)\) as before. For the small group take budget \(r\). For a nonempty larger group of dimension \(d_q\) take budget \(d_q\le r2^{-q}\), allowed by the first operator bound. The full cut on each group is contractive by the second. Thus the same geometric sum gives squared cut bounds \(C_m r^{1-1/p}\) for \(p\ge2\). The small group\textquotesingle s weighted cost is at most \(C_m\) and the others together cost at most \(2C_m\). Impose also the convex bound \(C_m |T|^2\) on the sum of squared norms, valid by orthogonality of groups. Minimax gives the first bound of (9) after moving the assigned slot to the front and averaging the others. The extra convex bound gives the second. Contracting the column index \(K\) against \(x\) cannot increase the cut norms, proving the third. Adding high and low parts proves (9).

\hypertarget{sec-why-interference-between-coordinates-costs-no-factor-of-their-number}{}

\subsection{Why interference between coordinates costs no factor of their number}\label{why-interference-between-coordinates-costs-no-factor-of-their-number}

Use the divergence rows of (7), now summing all the terms for measurement \(a\). Orthogonality of the original kernels within each order and (9) give \(\mathbb E UU^\top\preceq C_m I_d\). Again \(\mathbb E UB^\top=I_d\). Fix the orders \(p,n\) and the number \(l\ge1\) of contracted slots, with \(2l<p+n\). For a single coordinate in an orthonormal basis of the remaining original tensor slots, let \(D_{ij}\) be the coordinate of \(f_i\otimes_l f_j\). The auxiliary part of the unsymmetrized kernel at this coordinate is

\[\adjustbox{max width=\linewidth}{$\displaystyle              \left(\sum_{i,j}D_{ij} b_{ia}\otimes_l z_{jc}\right)_{a,c},
             \qquad z=h\ \text{or}\ b .$}\]

Write \(D_j\) for column \(j\) of \(D\) and \(B_j\) for the matrix of \(b(D_j)\) with the contracted slots on the row side. By homogeneity in (9),

\[\adjustbox{max width=\linewidth}{$\displaystyle              \sum_j\|B_j\|_{\rm op}^2\le C_m w_p(r_p)|D|^2 .$}\]

For the low part of \(z\) let \(Z_j\) be the analogous matrix of \((z_{jc})_c\). The required array is \(\sum_j B_j^* Z_j\) up to rearranging indices. Its squared norm is at most

\[\adjustbox{max width=\linewidth}{$\displaystyle        \Big(\sum_j\|B_j\|_{\rm op}^2\Big)\Big(\sum_j |Z_j|^2\Big)
       \le C_m w_p(r_p)|D|^2 r_n ,$}\]

using the total squared norm bound on the low part.

For the high part this argument would count every reuse of a direction. Instead expand the high part in an orthonormal basis of its range \emph{before} assigning slots. Its coefficient matrix \(P\) from the measurement index \(c\) into pairs \((j,u)\) of original coordinate and basis index is a contraction. Thus the high part of \(z_{jc}\) is \(\sum_u P_{ju,c} v_u\) with \(v_u\) the basis vectors for \(h\) or their assigned tensors for \(b\). Write \(V_u\) for their matrices on the contracted slots. Before applying \(P^*\) on the pair index the array has separate blocks \(B_j^* V_u\). Its squared norm is bounded by

\[\adjustbox{max width=\linewidth}{$\displaystyle        \sum_{j,u}|B_j^* V_u|^2
       \le \Big(\sum_j\|B_j\|_{\rm op}^2\Big)\Big(\sum_u |V_u|^2\Big)
       \le C_m w_p(r_p)|D|^2 r_n .$}\]

The last step counts the basis just once. Applying \(P^*\) cannot increase the norm.

The sum of \(|D|^2\) over the original coordinates equals \(\sum_{i\in K_p,j\in K_n}|f_i\otimes_l f_j|^2\). There are only boundedly many order and contraction choices for fixed \(m\), so Cauchy-Schwarz handles coincident chaos degrees. The fourth moment and score estimates in (7) now prove (8). For infinite input spaces the finite list of original and auxiliary tensors is approximated as there, restoring joint orthonormality of the measurement columns. The nonzero spectra of \(R_p\) are those of finite Gram matrices and hence the costs converge.

\textbf{Author contributions and AI assistance.} The author directed the research and contributed ideas that shaped the proof strategy. AI assistants contributed to the arguments, checks and exposition. Independent AI readers checked the central arguments. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}